\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{pdftitle={Sharp weighted autocorrelation inequalities and phase stability},
  pdfauthor={Kerem Kat}}
\newcommand{\R}{\mathbb R}
\newcommand{\Rea}{\operatorname{Re}}

\title{Sharp weighted autocorrelation inequalities and phase stability}
\author{Kerem Kat\\[2pt] \small Independent Researcher\\ \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We maximize the squared autocorrelation of a unit function on
$[0,1]$ with lag weight $s^p$. For every $p\ge0$ there is exactly
one nonnegative maximizer. All complex maximizers are obtained by
constant phase and modulation. We prove quadratic stability with
respect to this orbit and real analytic dependence on $p$. As
$p\to\infty$ the profile concentrates at both endpoints. After
normalization by the sharp value, the stability constant stays
bounded below for nonnegative functions, while its complex
counterpart has logarithm $-p\log_2 p+pQ(\log_2 p)+o(p)$.
We express the one-periodic function $Q$ in terms of the limiting
endpoint profile and prove that $Q$ is real analytic and nonconstant.
Interval arithmetic bounds its oscillation between
$4.6188\cdot10^{-8}$ and $4.6190\cdot10^{-8}$.

For $p=2$ we prove that the optimal stability quotient is attained
away from the extremizing orbit and is strictly smaller than its
local threshold. This holds for distance both to the orbit and to
the cone it generates.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 42A38, 42A16, 42A85.\par
\par}

\section{Introduction}\label{sec:introduction}

Which functions supported on a fixed interval have the largest
mean square overlap with their translates? As the weight on
long translations grows, an extremizer concentrates near the
two ends of the interval. Changing the relative phase of these
two peaks then barely changes the overlap in modulus. How small
can the loss be compared with the squared distance to the
extremizers?

Extend $f\in L^2([0,1];\mathbb C)$ by zero. Write
\[
 a_f(s)=\int_{\mathbb R} f(x+s)\overline{f(x)}\,dx,\qquad
 \widehat f(\xi)=\int_{\mathbb R}f(x)e^{-2\pi i x\xi}\,dx .
\]
For $p\ge0$ let $S_p$ be the best constant in
\begin{equation}\label{eq:sharp-power}
 J_p(f):=\int_0^1 s^p |a_f(s)|^2\,ds\le S_p\|f\|_2^4 .
\end{equation}
The autocorrelation has Fourier transform $P=|\widehat f|^2$.
Since $a_f(-s)=\overline{a_f(s)}$, Plancherel connects
\eqref{eq:sharp-power} at three powers to the size, fractional
smoothness and derivative of $P$.

\paragraph{Unweighted overlap, $p=0$.}
With $s^0=1$ we have
\[
 2J_0(f)=\|f*f\|_2^2=\|\widehat f\|_4^4 .
\]
Thus the sharp $L^2$ bound for autoconvolution and the sharp
$L^2$ to $L^4$ Fourier bound on the interval have the same
extremizers. Uniqueness of the nonnegative unit maximizer
\cite{rubtsov2026,srihari2026} and quadratic stability
\cite{srihari2026} are known here. We vary the lag weight,
keeping the square of the autocorrelation throughout.

\paragraph{Linear weight, $p=1$.}
The homogeneous half-derivative seminorm satisfies
\[
 \iint_{\mathbb R^2}\frac{|P(\xi+h)-P(\xi)|^2}{h^2}\,d\xi\,dh
 =8\pi^2 J_1(f).
\]
Indeed apply Plancherel in $\xi$ and integrate
$|e^{2\pi i s h}-1|^2/h^2$ in $h$, obtaining $4\pi^2|s|$
by Plancherel for an interval of length $|s|$.
The nonnegative unit maximizer is $1$, with $a_1(s)=1-s$ for
$0\le s\le1$ and $S_1=1/12$. Its deficit estimate helps
localize maximizers for smaller powers.

\paragraph{Quadratic weight, $p=2$.}
Set $J=J_2$, $S=S_2$ and $C_1=1/(4S)$. Differentiation of
the spectral density gives
\[
 \int_{\mathbb R}|P'(\xi)|^2\,d\xi=8\pi^2 J(f).
\]
We use the reciprocal normalization $C_1$ when computing upper
bounds from trial functions.

\paragraph{Extremizers and their stability.}
Denote the nonnegative unit maximizer by $u_p$, and put $w=u_2$.
Theorem~\ref{thm:power-all} proves existence and uniqueness,
classifies the complex maximizers, and shows that
$p\mapsto(u_p,S_p)$ is real analytic. The profile is strictly
positive and symmetric about $1/2$. Its endpoint values satisfy
$u_p(0)^2=u_p(1)^2=(p+1)/2$. For a unit function set
\[
 \mathcal O_p=\{e^{i(\theta+\tau x)}u_p:\theta,\tau\in\mathbb R\},
 \qquad \operatorname{dist}_p(f)=\operatorname{dist}_{L^2}(f,\mathcal O_p).
\]
The largest $\gamma_p$ such that
$1-J_p(f)/S_p\ge\gamma_p\operatorname{dist}_p(f)^2$ is bounded below by a
positive constant on every compact interval of powers.
At large powers Theorem~\ref{thm:power-large} gives
\[
 S_p\sim\frac1{4p}\sup_{\|v\|_{L^2(\mathbb R_+)}=1}
                       \int_0^\infty e^{-s}|(v*v)(s)|^2\,ds .
\]
The supremum has a unique nonnegative profile $u_\infty$, obtained
by magnifying either end of $u_p$ by a factor $p$. For nonnegative
functions the normalized stability inequality is uniform over the
entire half-line of powers.

With complex phases allowed, the two ends can move almost
independently. The cost of this motion is governed by the very
small value of $u_p$ at the midpoint. Theorem~\ref{thm:dyadic-phase}
gives
\[
 \log\gamma_p
 =2\log\big(u_p(1/2)/\sqrt p\big)+o(p)
 =-p\log_2 p+pQ(\log_2 p)+o(p).
\]
The one-periodic function $Q$ is close to $0.5005$ for all
arguments (Appendix~\ref{app:dyadic-amplitude}). It comes from a doubling
identity for the convex conjugate of a limit of logarithmic Laplace
transforms. The same identity determines the term of order $y$
in $\log u_\infty(y)$ as $y\to\infty$
(Theorem~\ref{thm:periodic-tilt}). A comparison of second
differences on the edge of a complex strip shows that $Q$ is
nonconstant (Proposition~\ref{prop:strict-dyadic}).

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\caption{Stability on the $L^2[0,1]$ unit sphere. Each constant is
the infimum of the indicated deficit divided by squared $L^2$
distance to the indicated set, omitting zero distances.
Here $\Delta_p=1-J_p(f)/S_p$ and $\mathbb R_+\mathcal O_2$
allows an arbitrary nonnegative multiple.}
\label{tab:ac-stability}
\begin{tabular}{@{}llll@{}}
\hline
Inputs & Deficit & Reference set & Conclusion\\
\hline
Complex, $0\le p\le P_*$ & $\Delta_p$ & $\mathcal O_p$
  & $\inf_{[0,P_*]}\gamma_p>0$ for $P_*<\infty$\\
Nonnegative, $p\ge0$ & $\Delta_p$ & $\{u_p\}$
  & Uniform positive lower bound\\
Complex, $p\to\infty$ & $\Delta_p$ & $\mathcal O_p$
  & \shortstack[l]{$\log\gamma_p=-p\log_2 p$\\
$\quad{}+pQ(\log_2 p)+o(p)$}\\
Complex, $p=2$ & $S-J(f)$ & $\mathcal O_2$
  & Attained, $0<c_1<0.0144935$\\
Complex, $p=2$ & $S-J(f)$ & $\mathbb R_+\mathcal O_2$
  & Attained, $0<c_2<0.015645$\\
\hline
\end{tabular}
\end{table}

Table~\ref{tab:ac-stability} separates the two normalizations.
In particular $c_1=S\gamma_2$. For nonnegative $f$ the
triangle inequality makes $u_p$ a nearest point of the orbit.
At $p=2$ the two unnormalized quotients have the same limit
inferior at the orbit, strictly between $.0414$ and $.044$. Their global
minimizers therefore stay a positive distance from the orbit.
After a constant phase change, every minimizer for $c_2$
satisfies $f(x)=\overline{f(1-x)}$. Proposition~\ref{prop:global-reflection}
also gives sufficient conditions for this symmetry at $c_1$.

\paragraph{Methods and computation.}
For $p\ge1$ a comparison of the differentiated Euler equations
gives uniqueness directly. The endpoint formula eliminates
boundary terms in the comparison. The same calculation orders
positive critical points by their Dirichlet energies and gives
a test for identifying the maximizer
(Propositions~\ref{prop:power-order} and~\ref{prop:power-slope}).
Below one, a curvature term changes sign. We instead localize
all maximizers near the constant by exploiting the two orthogonal
Fourier bases with integer and half-odd-integer frequencies.
Section~\ref{sec:power-convex} treats weights without homogeneity
and relates uniqueness to differentiability under dilation.
At the quadratic weight a normalized cubic iteration starting at
the constant one reaches a region of contraction after three steps
(Theorem~\ref{thm:constant-start}). Polynomial projection gives
a deterministic algorithm for enclosing $C_1$ to $B$ bits in
time polynomial in $B$ (Corollary~\ref{cor:single-polynomial-bits}).
Theorem~\ref{thm:orbit-attainment} proves the last two rows
of Table~\ref{tab:ac-stability}. An entropy formulation in
Proposition~\ref{prop:entropy-minimum} gives another interpretation
of the same sharp autocorrelation value.

\paragraph{The classical unweighted problem.}
Garsia, Rodemich and Rumsey \cite[Theorems~2.1 and~3.1]{grr1969}
maximized the squared $L^2$ norm of a continuous positive definite
function supported on $[-1,1]$ with value one at zero. They factored
the function as an autocorrelation and reduced the maximization to
nonnegative even unit factors on $[-1/2,1/2]$ decreasing away from
the origin. Translating the factor to $[0,1]$ and integrating over
both signs of the lag gives exactly $2S_0$. In that symmetric
decreasing class they proved uniqueness for the cubic Euler equation
at or above the constant trial value $2/3$ and studied an iteration
for the extremizer \cite[Theorem~6.1 and \S7]{grr1969}.

With our Fourier convention the transform of $f(\,\cdot+1/2)$
has spectrum in $[-1/2,1/2]$. Thus $2S_0$ is the fourth power of
the sharp Nikolskii constant from $L^2$ to $L^4$ for this band.
Srihari \cite[Theorems~1 and~9.12e]{srihari2026} proves uniqueness
up to the two symmetries, nondegeneracy and quadratic stability
for the Nikolskii inequality with target exponent $q>2$. At
$q=4$ the two symmetries become constant phase and modulation of
$f$. Rubtsov \cite[Lemmas~5.1--5.3]{rubtsov2026} also treats the
unweighted variational problem and proves uniqueness of its
nonnegative maximizer. For bounds on the Nikolskii constant via
concentration, see Garrido, Persico and Zelent
\cite[Theorem~1]{garrido2026}.

The Nikolskii and lag-weight families meet at $q=4$, $p=0$.
Our proof includes this point to give uniform stability as
$p\downarrow0$ and analytic continuation through zero.

The same value occurs in random matrix theory. Let $\Pi$ be the
Fourier projection onto $[-1/2,1/2]$. By Plancherel and the formula
for $J_0$ above, $\|\Pi\|_{L^2(\mathbb R)\to L^4(\mathbb R)}^4=2S_0$.
Sen and Vir\'ag \cite[Theorem~1 and Appendix~A.3]{senvirag2013}
identify the square of this operator norm as the limiting constant
for the normalized top eigenvalue of a random Toeplitz matrix.
Other autocorrelation problems vary both the lag average and the
normalization. For example, Madrid and Ramos
\cite[Theorem~1.1]{madridramos2020} bound an interval average of
the autocorrelation itself by a multiple of $\|f\|_1\|f\|_2$ on the line.

\paragraph{Stability and the choice of distance.}
For the Fourier transform on the line, Christ
\cite[Theorem~1.1]{christ2014} obtains a quadratic deficit in the
Hausdorff--Young inequality, in particular from $L^{4/3}$ to $L^4$,
with distance to the Gaussians. Here the support constraint and the
$L^2$ normalization lead to the orbit $\mathcal O_p$.
Even when the second variation gives a local bound, a function
farther from the orbit may give a smaller quotient. K\"onig
\cite[Theorem~1]{koenig2022} proves such a strict inequality for
the Bianchi--Egnell quotient in the Sobolev inequality.
At $p=2$ we establish this separation for both distances in the
last two rows of Table~\ref{tab:ac-stability} and prove attainment.

\begin{table}[htbp]
\centering\small
\caption{From the optimizing profile to stability. The lag exponent
is $p$ and $S_p$ denotes the sharp value of $J_p$.}
\label{tab:proofs}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Main step & Proof location\\
\midrule
$u_p$, nonnegative maximizer & Comparison and continuation & Theorem~\ref{thm:power-all}\\
$u_p$ at large $p$ & Endpoint rescaling & Theorem~\ref{thm:power-large}\\
$\gamma_p$, phase stability & Dyadic recursion & Theorem~\ref{thm:dyadic-phase}\\
$Q$, periodic correction & Interval bounds & Appendix~\ref{app:dyadic-amplitude}\\
$S_2$ from iteration & Contraction on a cap & Theorem~\ref{thm:constant-start}\\
$c_1,c_2$ at $p=2$ & Strict threshold gap & Theorem~\ref{thm:orbit-attainment}\\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier
\noindent\begin{minipage}{\linewidth}
\tableofcontents
\end{minipage}

\section{Comparing two maximizers for power weights}\label{power-unique}

The key is to compare the derivatives of two Euler equations.
The boundary terms disappear because a dilation identity fixes
the endpoint values. Averaging the two imaginary second variations
then retains a squared derivative of the autocorrelation of the
difference. This term proves uniqueness even at the linear weight.

\begin{theorem}[Uniqueness for convex powers]\label{thm:power-comparison}
For every real $p\ge1$ there is exactly one nonnegative unit
maximizer $u$ in \eqref{eq:sharp-power}. It is strictly positive on $[0,1]$, symmetric about
$1/2$, of class $C^1[0,1]$, and $u(0)^2=u(1)^2=(p+1)/2$.
All complex unit maximizers are $e^{i(\theta+\tau x)}u(x)$ for
real $\theta,\tau$.
\end{theorem}
\begin{proof}
\emph{Existence and support.}
The constant trial gives $S_p>0$. Take a nonnegative maximizing
sequence $f_j$ by $|a_f|\le a_{|f|}$. After extracting a weak limit
$u$, we have $u\ne0$ since $J_p(f_j)\le\int_0^1 a_{f_j}
=(\int f_j)^2/2$. In fact
the mixed correlations of $u$ with $r_j=f_j-u$ tend strongly to
zero by compactness of the integral operators with kernels $u(x\pm s)$.
Also $a_{r_j}\rightharpoonup0$ in $L^2(0,1)$, since testing
against $q\in L^2(0,1)$ gives a quadratic form in $r_j$ with
Hilbert--Schmidt kernel $\mathbf1_{x>y}q(x-y)$. Hence
$J_p(f_j)=J_p(u)+J_p(r_j)+o(1)$ and $1\le t^2+(1-t)^2$
for $t=\|u\|_2^2>0$. Thus $t=1$ and the supremum is attained.

Every nonnegative unit maximizer $u$ satisfies
\[
 S_p u=K_u*u \quad\text{on }[0,1],\qquad
 K_u(d)=\tfrac12 |d|^p a_u(|d|)
\]
by first variation. The kernel is continuous, so $u$ has a continuous
representative. Since $a_u(0)=1$, the kernel is positive at all
sufficiently small nonzero distances. The equation propagates
positivity from an open interval where $u>0$ to its neighborhood
and by iteration to all of $[0,1]$.
For reflection symmetry define $v(x)^2=(u(x)^2+u(1-x)^2)/2$
with $v\ge0$. Cauchy--Schwarz on the two-component vectors
$(u(x),u(1-x))$ gives $a_v\ge a_u$. Since the norms agree,
equality holds at almost every lag. Thus the vectors are parallel
at almost every pair of points. The ratio $u(x)/u(1-x)$ is constant
and reflection gives the value one.

For a complex maximizer $f$, let $u=|f|$ and $\rho=f/u$. Equality
of the objectives forces $|a_f|=a_u$ by continuity. Equality in the
triangle inequality gives
$\rho(y)\overline{\rho(x)}=P(y-x)$ for almost every pair $x<y$,
where $P(s)=a_f(s)/a_u(s)$ is continuous and unimodular for
$0\le s<1$. Applying this relation to triples and integrating over
the base point gives $P(s+t)=P(s)P(t)$ for almost every $s,t>0$
with $s+t<1$, hence everywhere there. A continuous argument near
zero is locally additive, hence linear. Subdivision gives
$P(s)=e^{i\tau s}$ throughout, so $\rho(x)=e^{i(\theta+\tau x)}$
almost everywhere. Conversely these phase factors preserve $|a_f|$.

\emph{Regularity and endpoints.}
Write $U$ for the zero extension of $u$, $M=\|U\|_\infty$ and
$\mu(h)$ for the modulus of continuity of $u$ on $[0,1]$.
Let $\omega(h)$ be the modulus of its autocorrelation on the line.
Choose $\phi\in C_c^1(\mathbb R)$ with $\|U-\phi\|_1<S_p$.
For $|\tau|\le h$ write $\Delta_\tau U(y)=U(y+\tau)-U(y)$.
Then
\[
 \Delta_\tau a_u(s)=\int\Delta_\tau U(x+s)\phi(x)\,dx
    +\int\Delta_\tau U(x+s)(U-\phi)(x)\,dx .
\]
Moving the difference onto $\phi$ bounds the first term by
$h\|\phi'\|_\infty\|U\|_1$. In the second term the two arguments
of $U$ straddle an endpoint on a set of length at most $2h$,
costing at most $2hM(M+\|\phi\|_\infty)$. Elsewhere the difference
is bounded by $\mu(h)$. Thus $\omega(h)\le S_p\mu(h)+Ch$.
The Euler equation, $\|U\|_1\le1$ and the Lipschitz constant $p$
of $|s|^p$ on $[-1,1]$ give $2S_p\mu(h)\le ph+\omega(h)$.
Absorption proves both Lipschitz bounds, including at $p=1$.
The zero-extended kernel has integrable weak derivative
since it vanishes at $\pm1$. The convolution equation now gives
$u\in C^1[0,1]$ by continuity of translations of $K_u'$ in $L^1$.

To compute the endpoints, first observe that
\[
 \int_0^1sK_u'(s)a_u(s)\,ds
 =\frac p2 S_p+\frac14\int_0^1s^{p+1}(a_u^2)'\,ds
 =\frac{p-1}4 S_p .
\]
Pairing the equation with $xu'$ and integrating by parts in $x$,
then interchanging $x,y$ in half the term containing $K_u'(x-y)$,
gives $(u(1)^2-1)/2=u(1)^2-1-(p-1)/4$. Thus both endpoint
values equal $\sqrt{(p+1)/2}$.

\emph{Comparing the equations.}
For real $k$ write
$b_{k,u}(s)=\int[k(x+s)u(x)-u(x+s)k(x)]\,dx$.
Variation along $(u+i\epsilon k)/\|u+i\epsilon k\|_2$ yields
\[
 0\le D_u(ik):=2\langle k,S_p k-K_u*k\rangle
                   -\int_0^1 s^p b_{k,u}(s)^2\,ds .
\]
Indeed the unnormalized correlation is
$a_u+i\epsilon b_{k,u}+\epsilon^2a_k$.
Take two nonnegative unit maximizers $u,v$ and set
\[
 w=(u+v)/2,\quad h=(u-v)/2,\quad c=(a_u-a_v)/2,\quad
 \bar K=(K_u+K_v)/2,\quad L=(K_u-K_v)/2 .
\]
Then $L(s)=|s|^pc(|s|)/2$ and
$c(s)=\int[h(x+s)w(x)+w(x+s)h(x)]\,dx$. Subtraction gives
$S_p h-\bar K*h=L*w$. As $h(0)=h(1)=0$, differentiation
commutes with convolution on the left. Also $c'=b_{h',w}$ and
$2a_h'=b_{h',h}$ by integration by parts. Pairing the differentiated
equation with $2h'$ and grouping opposite lags yields
\begin{align*}
 2\langle h',S_p h'-\bar K*h'\rangle
 &=2\int_0^1 L'(s)c'(s)\,ds\\
 &=\int_0^1 s^p(c')^2\,ds
     -\frac{p(p-1)}2\int_0^1 s^{p-2}c^2\,ds .
\end{align*}
The boundary term $\frac p2[s^{p-1}c^2]_0^1$ vanishes by support
at one and normalization at zero. Since $c$ is Lipschitz,
$c(s)=O(s)$ at zero, so the last
integral is finite even at $p=1$. Averaging the two imaginary
variations and using the parallelogram identity gives
\begin{equation}\label{power-difference}
 0\le\frac{D_u(ih')+D_v(ih')}2
 =-\frac{p(p-1)}2\int_0^1s^{p-2}c^2\,ds
      -4\int_0^1 s^p(a_h')^2\,ds\le0 .
\end{equation}
For every $p\ge1$ the second term forces $a_h$ to be constant.
Hence $\|h\|_2^2=a_h(0)=a_h(1)=0$, proving uniqueness.
\end{proof}

\begin{lemma}\label{lem:power-regularity}
For $p=2$ the maximizer $w=u_2$ belongs to $C^\infty[0,1]$.
\end{lemma}
\begin{proof}
If $w\in C^r[0,1]$ for $r\ge1$ then
$a_w(s)=\int_0^{1-s}w(x+s)w(x)\,dx$ is $C^r$ on the closed
positive lag interval, including one-sided derivatives. So is
$K_w(s)=s^2a_w(s)/2$ on that interval. Differentiate the
convolution equation once on the kernel. The resulting formula
\[
 S w'(x)=\int_0^x K_w'(t)w(x-t)\,dt
        -\int_0^{1-x} K_w'(t)w(x+t)\,dt
\]
can be differentiated $r$ more times, since the boundary terms
involve at most $r-1$ derivatives of $K_w'$. Induction from
Theorem~\ref{thm:power-comparison} proves the assertion.
\end{proof}

\section{Ordering and linearization of Euler states}\label{sec:power-deform}

Use the notation of Theorem~\ref{thm:power-comparison}. On real
$L^2[0,1]$ put
\[
 G_P(f)(x)=\tfrac12\int_0^1 P(|x-y|)a_f(|x-y|)f(y)\,dy,
 \qquad \Phi_P(f)=G_P(f)/\|G_P(f)\|_2
\]
where the denominator is nonzero. We use a subscript $p$ for the
weight $P(s)=s^p$. A positive Euler state is a strictly positive
$C^1[0,1]$ unit function $u$ satisfying $G_p(u)=J_p(u)u$.
Set $E(u)=\int_0^1 |u'|^2$. No boundary jumps from the zero
extension enter $E$.

\begin{proposition}[Opposite ordering of energy and slope]\label{prop:power-order}
Let $p\ge1$ and let $u,v$ be positive Euler states. Write
$U=J_p(u)$, $V=J_p(v)$, $h=(u-v)/2$, $c=(a_u-a_v)/2$. Then
\[
 (U-V)(E(u)-E(v))
 \le -2p(p-1)\int_0^1s^{p-2}c^2\,ds
       -16\int_0^1s^p(a_h')^2\,ds .
\]
In particular distinct states have strictly opposite ordering by
$J_p$ and $E$. The positive maximizer of $J_p$ is the unique state
of least $E$. At $p=1$ it is the constant one, and $S_1=1/12$.
\end{proposition}
\begin{proof}
The endpoint calculation of Theorem~\ref{thm:power-comparison}
uses just the equation at its own level. Apply it also to the
reflected state to get $h(0)=h(1)=0$. The imaginary variation
$D_u(ik)$ there, defined with $U$ replacing $S_p$, is nonnegative
for every real $k$. Indeed write $\psi=k/u$,
$d\mu_s(x)=u(x+s)u(x)\,dx$ on $[0,1-s]$, and
$d_s\psi(x)=\psi(x+s)-\psi(x)$. Use the eigenfunction equation to replace $U\|k\|_2^2$
by $\int\psi^2 u(K_u*u)$. Symmetrizing the two variables gives
$2\langle k,Uk-K_u*k\rangle
=\int_0^1s^p a_u(s)\int(d_s\psi)^2d\mu_s\,ds$.
Thus
\[
 D_u(ik)=\int_0^1s^p\left[
 a_u(s)\int(d_s\psi)^2d\mu_s-
 \left(\int d_s\psi\,d\mu_s\right)^2\right]ds\ge0 .
\]
The last inequality follows from Cauchy--Schwarz since the mass
of $\mu_s$ is $a_u(s)$. The same holds for $v$. With $w,\bar K,L$ as in the comparison
proof, subtracting now gives
\[
 \tfrac12(U+V)h-\bar K*h=L*w-\tfrac12(U-V)w .
\]
Differentiate, pair with $2h'$ and average the imaginary forms
as in \eqref{power-difference}. The extra term on the right is
$-(U-V)\langle w',h'\rangle=-(U-V)(E(u)-E(v))/4$.
This proves the inequality. The last integral in the statement
vanishes only when $a_h(0)=a_h(1)$, hence $h=0$.
For $p=1$ the constant one is a state since $s(1-s)$ is
symmetric around $1/2$ and $\int_0^1 s(1-s)^2\,ds=1/12$.
It minimizes $E$ and therefore maximizes $J_1$.
\end{proof}

In particular $1/30\le S\le1/12$ by the constant trial and
$s^2\le s$ on $[0,1]$.

\begin{lemma}[Transverse gap and local contraction]\label{lem:power-linearization}
For $p\ge1$, the real symmetric constrained Hessian of $J_p$ at
the maximizer $u_p$ is strictly negative with a spectral gap.
The derivative of the normalized map $\Phi_p$ at $u_p$ on the real
symmetric space has operator norm strictly less than one.
\end{lemma}
\begin{proof}
Work on the real reflection-symmetric subspace. Fix $p$ and write
$u=u_p$, $A=DG_p(u)$, $K(s)=|s|^p a_u(|s|)/2$. For a real
direction $h$ let $c_h$ be the differential of $a_u$ in direction $h$
and $k_h(s)=|s|^p c_h(|s|)/2$. Then
\[
 Ah=K*h+k_h*u,\qquad
 \langle h,Ah\rangle=\langle h,K*h\rangle+
                    \tfrac12\int_0^1 s^p c_h(s)^2\,ds .
\]
Thus $A$ is compact self-adjoint by the square-integrable kernels
of convolution and $h\mapsto c_h$. We have $Au=3S_pu$ and
$DJ_p(u)h=4S_p\langle u,h\rangle$. On $u^\perp$ the quadratic
form of $A$ is bounded above by $S_p I$ by the second derivative
test on the sphere. Its lower edge is strictly above $-S_p$.
Indeed $\langle h,K*h\rangle\ge-\langle |h|,K*|h|\rangle
\ge-S_p\|h\|^2$ by the positive eigenfunction equation and
$2ab\le a^2+b^2$ applied after division by $u$. Equality in the
first inequality is impossible for nonzero $h$ by taking two points
of the same sign and using positivity of the kernel almost everywhere.
Compactness excludes $-S_p$ as a spectral limit.

For $p>1$ suppose $Ah=S_p h$ with $h\perp u$. Then $h$ is $C^1$
since $K$ is $C^1$ and convolution of the continuous $k_h$ with
$u$ is differentiable by shifting the derivative onto $u$ with
endpoint terms. For any real $C^1$ function $f$ the endpoint calculation gives
\[
 \int_0^1 x f' G_p(f)=f(1)G_p(f)(1)-(p+3)J_p(f)/4
\]
by the same integration by parts, using $J_p(f)$ in place of
$S_p$ in the integral of $s K_f'(s)a_f(s)$. Its differential at $u$ in
direction $h$ gives $S_p h(1)u(1)=2S_p h(1)u(1)$. Thus $h$
vanishes at both ends by reflection. Differentiate the eigenvector
equation and pair with $2h'$ as in \eqref{power-difference}.
Using $c_h'=b_{h',u}$ gives
\[
 0\le D_u(ih')=-\tfrac12 p(p-1)\int_0^1s^{p-2}c_h^2\,ds .
\]
Hence $c_h=0$ and $K*h=S_p h$. Equality in the positive
eigenfunction bound forces $h/u$ constant by the strictly
positive kernel off a null set. Orthogonality gives $h=0$.

At $p=1$ there is exact cancellation. For symmetric $h$ of mean
zero we have $\int xh=0$, $c_h(s)=-2\int_0^s h$, and
$c_h(1-s)=-c_h(s)$. Thus $(K*h)'(x)=\int_0^x h$ and
$(k_h*1)'(x)=c_h(x)/2$. Consequently $Ah$ is constant and
orthogonal to $1$, so $Ah=0$.
In both cases the derivative of $\Phi_p$ at $u$ vanishes on $u$
and equals $A/S_p$ on $u^\perp$, with operator norm strictly
less than one by compactness.
\end{proof}

\subsection{A slope criterion for identifying the global maximizer}
\label{sec:power-slope}

\begin{proposition}[Identification by the derivative norm]\label{prop:power-slope}
Let $p>1$, $A=p(p-1)/2$, and let $v$ be a positive Euler state
in the notation of Proposition~\ref{prop:power-order}. If
\[
 E(v)<\left(\frac1{\pi^2}+\frac1{4\sqrt{A(p+3)}}\right)^{-1},
\]
then $v$ is the unique nonnegative unit maximizer of $J_p$.
In particular $E(v)\le4$ suffices for $p=2$.
\end{proposition}
\begin{proof}
Reflection preserves the Euler equation and level, so the strict
ordering in Proposition~\ref{prop:power-order} makes every positive
state symmetric. Let $u$ be the nonnegative unit maximizer given
by Theorem~\ref{thm:power-comparison}. Suppose $u\ne v$ and put
$\Delta=J_p(u)-J_p(v)>0$, $B=E(v)$. The ordering gives $E(u)<B$.
Use $w=(u+v)/2$, $h=(u-v)/2$, $a=(a_u+a_v)/2=a_w+a_h$
and $c=(a_u-a_v)/2$.

First $h\perp w$ and $\|h\|_2\le\|w\|_2$ by positivity.
Write $\operatorname{Var}(f)=\|f\|_2^2-(\int_0^1f)^2$.
Bessel's inequality applied to the constant one and the normalized
pair $h,w$ gives
\[
 1\le\frac{\operatorname{Var}(h)}{\|h\|_2^2}
     +\frac{\operatorname{Var}(w)}{\|w\|_2^2}.
\]
By the mean-zero Poincar\'e inequality on the half interval and
symmetry,
\[
 \|h\|_2^2\le\operatorname{Var}(h)+\operatorname{Var}(w)
 \le\frac{E(h)+E(w)}{4\pi^2}
 =\frac{E(u)+E(v)}{8\pi^2}<\frac B{4\pi^2}.
\]

Next $\Delta=4\int_0^1s^p ac\,ds$. Pair the average of the two
Euler equations with $h$. The two convolution terms on the right
pair to give
\[
 \frac{\Delta}2\|h\|_2^2
 =\int_0^1s^p\big(ac/2+c\,a_h\big)\,ds
 =\frac{\Delta}8+\int_0^1s^p c\,a_h\,ds .
\]
Set $X^2=\int_0^1s^{p-2}c^2\,ds$, $Y^2=\int_0^1s^p(a_h')^2\,ds$
with $X,Y\ge0$. By Proposition~\ref{prop:power-order},
$AX^2+4Y^2\le\Delta B/4$, so $XY\le\Delta B/(16\sqrt A)$.
Since $a_h(1)=0$, Cauchy--Schwarz gives
$a_h(s)^2\le Y^2\int_s^1 t^{-p}\,dt$ for $s>0$. Hence
\[
 \int_0^1s^{p+2}a_h(s)^2\,ds\le\frac{Y^2}{4(p+3)} .
\]
Combining these estimates gives
\[
 (1-B/\pi^2)\Delta
 \le 8\left|\int_0^1s^p c\,a_h\,ds\right|
 \le\frac{4XY}{\sqrt{p+3}}
 \le\frac{\Delta B}{4\sqrt{A(p+3)}} ,
\]
contrary to the hypothesis.
\end{proof}

\section{Concave powers and a class of nonconvex weights}
\label{sec:power-concave}

For $0<p<1$ the first term on the right of
\eqref{power-difference} changes sign. We use stability at the
linear weight to put all maximizers in a region of strict concavity.
In this subsection unmarked integrals are over $[0,1]$.

\begin{lemma}[Stability at the linear weight]\label{lem:power-linear-gap}
For a nonnegative symmetric unit function $f$ put $m=\int f$.
Then
\[
 1-m^2\le33\big(1/12-J_1(f)\big).
\]
More generally let $P$ be continuous and positive at interior lags
and suppose $Q(s)=(1-s)P(s)$ is symmetric about $1/2$ with strictly
negative Fourier coefficients at all nonzero integers. Then the
constant one is the unique nonnegative unit maximizer of
$\int P|a_f|^2$. This includes $P(s)=a s+b s^2(1-s)$ for
$a,b\ge0$, $a+b>0$.
\end{lemma}
\begin{proof}
For any nonnegative unit $f$, Cauchy--Schwarz on the overlap gives
\[
 \int P a_f^2\le\int Q a_{f^2}
 =\tfrac12\iint Q(|x-y|) f(x)^2 f(y)^2\,dx\,dy
 \le\tfrac12\int Q .
\]
Indeed the middle kernel is periodic in the difference by symmetry,
so the last inequality follows by taking Fej\'er means and using the
Fourier signs. Equality forces all nonconstant Fourier coefficients
of $f^2$ to vanish, and the constant attains equality. For
$q(s)=s(1-s)$ the nonzero coefficients of $q,q^2$ are respectively
$-2/(2\pi n)^2,-24/(2\pi n)^4$ by integration by parts.

Now let $f$ be symmetric, $F(s)=\int_0^s f^2$, $j=1/12$ and
$\Delta=j-J_1(f)$. Since $F(s)-s$ is antisymmetric and vanishes
at both ends, Parseval and the coefficients of $q$ give
$\int q a_{f^2}=j-\|F-s\|_2^2$. Thus $\|F-s\|_2^2\le\Delta$.
Put $A=1-F-a_f\ge0$ by symmetry and Cauchy--Schwarz. Expanding
the square and using antisymmetry gives
$\int s(1-F)^2=j+\|F-s\|_2^2/2$. Consequently
\[
 \int sA^2\le\int s A(1-F)\le\tfrac32\Delta,\qquad
 \int q A\le(\tfrac32+\sqrt{3/2})\Delta ,
\]
where the last estimate adds $\int sA(F-s)$ by Cauchy--Schwarz.
But $A(s)+A(1-s)$ equals one minus the periodic autocorrelation
of $f$. Using the Fourier signs of $q$ again gives
$\int q A\ge(1-m^2)/12$, as required.
\end{proof}

\begin{theorem}[Uniqueness near the linear weight]\label{thm:power-concave}
All conclusions of Theorem~\ref{thm:power-comparison} concerning the
maximizers hold also for $3/4\le p<1$. On the real symmetric unit
sphere the second variation at the maximizer is strictly negative
with a uniform gap throughout this range.
\end{theorem}
\begin{proof}
We normalize the weight so that the value at the constant
function is independent of $p$. The preceding deficit bound
limits the size of the mean-zero component. Stationarity along
that direction then puts all maximizers in one spherical cap,
where the second derivative is strictly negative on each
great circle.

The existence, support, symmetry and phase arguments of
Theorem~\ref{thm:power-comparison} apply
unchanged. For regularity, replace $ph$ in the estimate of
$2S_p\mu(h)$ by $2Mh$. Indeed the change of $|x-y|^p$ integrated
in $y$ costs at most $2h$ by its total variation on $[-1,1]$.
Thus the absorption still works and the kernel has integrable weak
derivative. The endpoint calculation is unchanged.

\paragraph{Normalizing the weight.}
Put
\[
 \alpha=(p+1)(p+2)(p+3)/24,\quad P(s)=\alpha s^p,\quad R=P-s,
 \qquad \mathcal J=\alpha J_p,\quad \mathcal S=\alpha S_p .
\]
Then $\mathcal J(1)=j=1/12$. The positive part of $R$ ends at
$r=\alpha^{1/(1-p)}\le e^{-13/12}<.34$, by $\log(1-x)\le-x$
on the three factors of $\alpha$. Thus
\[
 \int R_+=\frac{(1-p)r^2}{2(1+p)}<.0083 .
\]
Since $|a_f|\le1$ for unit $f$, we have
$j\le\mathcal S\le j+.0083<.092$, and every maximizer has
$\Delta=j-J_1(f)\le.0083$.

\paragraph{Expansion in a mean-zero direction.}
For a real symmetric mean-zero unit $g$ put $T(s)=-2\int_0^s g$.
Then $T(1-s)=-T(s)$, and $\|T\|_2\le1/\pi$ by the Dirichlet
inequality on the half interval. For real $x,y$,
\[
 a_{x+yg}=x^2(1-s)+xyT+y^2a_g,\qquad
 \mathcal J(x+yg)=jx^4+Lx^3y+Bx^2y^2+Cxy^3+Dy^4.
\]
We verify the uniform bounds
\begin{equation}\label{eq:power-concave-coeff}
 |L|\le.017,\qquad |B|\le.067,\qquad |C|\le.138,\qquad 0\le D\le.092 .
\end{equation}
By antisymmetry,
$L=\alpha\int [s^p(1-s)-s(1-s)^p]T$. On the first half interval
the bracket lies between zero and
$(1-p)s^p(1-s)(-\log s-s)$, using
$1-e^{-x}\le x$ and $\log(1-s)\le-s$. Thus
\[
 |L|\le\frac{\alpha(1-p)}{\pi}
 \left(2\int_0^1 s^{3/2}(1-s)^2(\log s+s)^2\,ds\right)^{1/2}
 <\frac{.189\sqrt{.075}}{\pi}<.017 .
\]
Here $\alpha(1-p)$ decreases on the given range by differentiation,
and the integral uses $\int s^a(\log s)^i=(-1)^ii!/(a+1)^{i+1}$
for $a>-1$.

For the linear weight both $L$ and $B$ vanish. Indeed
$2\int q a_g=-2\|\int_0^s g\|_2^2$ by the same primitive calculation
as in Lemma~\ref{lem:power-linear-gap}, canceling $\int sT^2$.
Hence $B=\int R[T^2+2(1-s)a_g]$. The term $\int RT^2$ is
nonpositive since
$P(s)+P(1-s)\le2\alpha 2^{-p}\le1$ by concavity and
monotonicity of $\alpha 2^{-p}$ in $p$. Moreover
$P(s)+P(1-s)\ge\alpha$ and $\alpha\ge.75$. Therefore
\[
 |B|\le\frac{1-.75}{2\pi^2}
          +2\left(2\int R_+(s)(1-s)\,ds+\frac{1-p}{24}\right)<.067,
\]
using $\int R(s)(1-s)\,ds=(p-1)/24$ and $|a_g|\le1$.
Finally $D\le\mathcal S$ and
$|C|=|2\int PTa_g|\le2\sqrt{\mathcal S/(2\pi^2)}<.138$
since $\int PT^2\le1/(2\pi^2)$.

\paragraph{Localization.}
Write a nonnegative unit maximizer as $f=m+dg$ with
$d=\sqrt{1-m^2}$ and set $t=d/m$. We may take $d>0$ throughout
this step. Lemma~\ref{lem:power-linear-gap} gives $d^2\le33\Delta$,
so $t<.62$. For $J_1$ the corresponding coefficients satisfy
$L=B=0$, $D\le j$ and $|C|\le2\sqrt{j/(2\pi^2)}<.131$.
Consequently
\[
 \Delta\ge d^2\frac{1/6-.131t}{1+t^2}.
\]
Using $\Delta\le.0083$ twice gives first $t<.40$ and then
$t<.31$. Stationarity of $\mathcal J(1+tg)/(1+t^2)^2$ gives
\[
 0=L(1-3t^2)+2Bt(1-t^2)-4jt+C(3t^2-t^4)+4Dt^3 .
\]
By \eqref{eq:power-concave-coeff} this is at most
$.017-(1/3-.134)t+.363t^2+.234t^3$.
The polynomial is convex for $t\ge0$ and negative at $.12$ and
$.31$, so $t<.12$.

\paragraph{Strict concavity.}
On the real symmetric unit sphere consider the cap
$\int f\ge\sqrt{1-\eta^2}$ with $\eta=.12$. For a unit tangent vector $k$ write
$f=m+h$, $k=n+l$ with $h,l$ mean-zero. We have
$\|h\|_2\le\eta$, $|n|\le\eta$ by Bessel's inequality and
$\|l\|_2\le1$. The coefficient bounds in
\eqref{eq:power-concave-coeff} also bound the multilinear forms on
mean-zero unit inputs. For $B$ use polarization of a quadratic
form. For $C,D$ use the mixed correlation
$(a_{g_1+g_2}-a_{g_1-g_2})/4$, whose $L^2(P\,ds)$ norm is at most
$\sqrt{\mathcal S}$ by the parallelogram identity. Apply the same
Cauchy--Schwarz estimates to each pairing of inputs.
It follows that
$\mathcal J(f)\ge j(1-\eta^2)^2-.017\eta-.067\eta^2-.138\eta^3>.077$.
Expanding at $m+zn$ and $h+zl$, the coefficient of $z^2$ in
$\mathcal J(f+zk)$ is at most
\[
 6(j+.092)\eta^2+3(.017+.138)(\eta+\eta^3)
       +.067(1+4\eta^2+\eta^4)<.143 .
\]
Thus the second derivative on every unit-speed great circle in
the cap is at most $2(.143)-4(.077)<-.02$. The shorter great-circle
arc between two cap points stays in the cap by sine interpolation.
All nonnegative unit maximizers lie there, so strict concavity
proves uniqueness and gives the asserted gap.
\end{proof}

\subsection{Uniqueness down to the unweighted problem}
\label{sec:power-all}

Two estimates extend the preceding argument to zero. Sampling the
Fourier transform on the half-integers controls the mean of a
maximizer. Integrating the signed quadratic term against a primitive
then gives a one-sided bound strong enough to exclude a second state
at the maximum.

\begin{theorem}[Extremizers and quadratic stability for all powers]\label{thm:power-all}
For every $p\ge0$, including $s^0=1$, the nonnegative unit maximizer
$u_p$ of $J_p$ is unique and the conclusions on regularity, endpoints
and complex phases in Theorem~\ref{thm:power-comparison} hold.
The map $p\mapsto (u_p,S_p)$ is real analytic into
$L^2[0,1]\times\mathbb R$. For each finite $P_*>0$ there is $c_*>0$
such that for every $0\le p\le P_*$ and every complex unit $f$,
\[
 S_p-J_p(f)\ge c_*\inf_{\theta,\tau\in\mathbb R}
      \|f-e^{i(\theta+\tau x)}u_p\|_2^2 .
\]
\end{theorem}
\begin{proof}
We first write the maximizing function as a constant times
$1+tg$, with $g$ a mean-zero unit vector. A Fourier estimate
bounds $t$ from above. Bounding three coefficients of the
quartic in $t$ then excludes all $t\ge1/5$ in that range.
This yields a ball on which the constrained deficit is strictly
convex in the mean-zero coordinate. Finally we treat the complex
directions and use compactness to pass from local to global
stability.

For uniqueness it remains to consider $0\le p\le3/4$. The existence
and regularity arguments of Theorem~\ref{thm:power-concave} apply,
including at zero where the weight is constant. We use its notation
$\alpha=(1+p)(2+p)(3+p)/24$, $P(s)=\alpha s^p$,
$\mathcal J=\alpha J_p$, $\mathcal S=\alpha S_p\ge j=1/12$ and
$r=\alpha^{1/(1-p)}$. All unmarked integrals are over $[0,1]$.

\paragraph{A lower bound on the mean.}
For a real unit function $f$ write $m=\int f$ and
$\widehat f(\xi)=\int f(x)e^{-2\pi i x\xi}\,dx$.
Parseval for the zero-extended correlation on $[-1,1]$ gives
\[
 4J_0(f)=\sum_{n\in\mathbb Z}|\widehat f(n/2)|^4
 \le m^4+\tfrac12(1-m^2)^2+\tfrac12=:W(m^2).
\]
Indeed on each of the integer and half-odd-integer lattices the
squares sum to one. Away from zero they occur in equal opposite
pairs, giving the factor $1/2$ in the fourth-power bounds.
For a nonnegative maximizer of $J_p$ we also have
\[
 j/\alpha\le J_p(f)\le J_0(f)^{1-p}j^p,\qquad
 \frac{1}{12r}\le J_0(f)\le\int a_f=m^2/2
\]
by H\"older and the linear-weight bound. The function $r$ increases
with $p$, since $\log\alpha$ is concave and vanishes at one.
At $p=3/4$ we have $r<.32$, so $m^2>1/2$. In particular
$W(m^2)\ge1/(3r)$ is on the increasing part of $W$.

\paragraph{Coefficient estimates.}
As before let $g$ be a symmetric real mean-zero unit direction,
$H(s)=\int_0^s g$, $T=-2H$, and write
\[
 \mathcal J(1+tg)=j+Lt+Bt^2+Ct^3+Dt^4.
\]
The preceding sampling inequality at mean zero gives $J_0(g)\le1/4$.
H\"older and $\int PT^2\le\alpha 2^{-p}/\pi^2$ therefore yield
\[
 D\le d_p:=\frac{\alpha}{4\,3^p},\qquad
 |C|\le 2\sqrt{d_p\int PT^2}\le c_p:=\frac{\alpha}{\pi\,6^{p/2}} .
\]
The same bounds hold for the polarized forms on mean-zero symmetric
unit inputs by the mixed correlation argument of
Theorem~\ref{thm:power-concave}.

To bound $L$, put $A(x)=\int_0^x s^p(1-s)\,ds$ and
$U(x)=A(x)+A(1-x)$. Integration by parts gives
$L=2\alpha\int g U$. With $q(x)=x(1-x)$, for $0<x<1/2$ we have
\[
 0\le U'(x)=q(x)^p\big((1-x)^{1-p}-x^{1-p}\big)
       \le (1-p)q(x)^{p/2}q'(x).
\]
The last step is $\sinh((1-p)y)\le(1-p)\sinh y$ at
$y=\tfrac12\log((1-x)/x)$. By symmetry and concavity of
$z^{p/2}$, integration in the $q$ variable gives
\[
 |U(x)-U(y)|\le(1-p)|q(x)-q(y)|
                 \left(\frac{q(x)+q(y)}2\right)^{p/2}.
\]
The measure on the square proportional to $(q(x)-q(y))^2\,dx\,dy$
has mean $1/7$ for $(q(x)+q(y))/2$, since the first three moments
of $q$ are $1/6,1/30,1/140$. Squaring and using Jensen with this
measure gives $\operatorname{Var}(U)\le(1-p)^2 7^{-p}/180$.
Consequently
\[
 |L|\le l_p:=\frac{\alpha(1-p)}{\sqrt{45}\,7^{p/2}}.
\]

For $B$ we only need an upper bound. Extend $H$ by zero and put
$V(s)=\int_{\mathbb R}(H(x+s)-H(x))^2\,dx$. Since $H$ vanishes
at both ends, $V''=2a_g$ in distributions. For $0<p<1$,
integrating twice gives
\[
 2\int s^p a_g(s)\,ds
 =-p(1-p)\int_0^\infty s^{p-2}V(s)\,ds
 \le -p(1-p+2^{2-p})\|H\|_2^2 .
\]
Indeed $V(s)=O(s^2)$ at zero and is constant past one. In the
double integral over $x<y$ the part inside the unit square is at
least $\|H\|_2^2$ since $(y-x)^{p-2}\ge1$ and $\int H=0$.
The part outside contributes
$\int H(x)^2[x^{p-1}+(1-x)^{p-1}]\,dx/(1-p)$.
For the other power, integration by parts on the square gives
\[
 -2\int s^{p+1}a_g(s)\,ds
 =p(p+1)\iint (|x-y|^{p-1}-1)H(x)H(y)\,dx\,dy
 \le(p+1)(2^{1-p}-p)\|H\|_2^2 .
\]
Here the subtracted constant integrates to zero, and the remaining
nonnegative kernel has row integrals bounded by $2^{1-p}/p-1$.
Using $\int s^p T^2\le4\cdot2^{-p}\|H\|_2^2$ by symmetry and
$\|H\|_2\le1/(2\pi)$, we conclude that
\[
 B=\alpha\int s^p[T^2+2(1-s)a_g]\,ds
 \le b_p:=\frac{\alpha}{4\pi^2}\big((6-2p)2^{-p}-2p\big).
\]
Continuity gives this bound also at zero.

\paragraph{Excluding distant maximizers.}
For a nonnegative maximizer $f=m(1+tg)$ take $t=\sqrt{m^{-2}-1}$.
If $t>0$, stationarity of
$\mathcal J(1+tg)-\mathcal S(1+t^2)^2$ gives
\[
 0=L+(2B-4\mathcal S)t+3Ct^2+4(D-\mathcal S)t^3
 \le l_p-(1/3-2b_p)t+3c_pt^2 .
\]
The table gives upper bounds $l,b,c$ for $l_p,b_p,c_p$ and
$T_0$ for $t$ on $(i-1)/8\le p\le i/8$.
\[
 \begin{array}{c|cccc}
 i&l&b&c&T_0\\\hline
 1&.038&.042&.089&.39\\
 2&.036&.042&.097&.45\\
 3&.034&.042&.105&.51\\
 4&.030&.042&.112&.56\\
 5&.026&.036&.118&.60\\
 6&.020&.030&.123&.65
 \end{array}
\]
Here are details to verify the bounds. Logarithmic differentiation
shows that $l_p$ decreases and $c_p,d_p$ increase, with
$d_{3/4}<.083$. For $b_p$ use $2^{-p}\le1-p/2$, giving
$4\pi^2 b_p\le M(p)=\alpha(1-p)(6-p)$. At $p=1/4$ we have
$M<1.643$, $|(\log M)'|<.045$, and throughout the interval
$(\log M)''\le-1$. Thus $M\le1.643\exp(.045^2/2)<1.646$.
On $[1/2,3/4]$ the exact $b_p$ decreases. Indeed the bracket in
$b_p$ is below $2.54$, its derivative is below $-4$, and
$(\log\alpha)'<1.36$. Use its value at the left endpoint of each
of the last two rows. For $T_0$ the check is
$W(1/(1+T_0^2))<1/(3r(i/8))$, writing $r(p)=\alpha^{1/(1-p)}$.
These endpoint tests reduce to rational powers and $3.14<\pi$.
In every row $l-(1/3-2b)t+3ct^2$ is negative at both $.2$ and
$T_0$ by substitution. Convexity now forces $t<.2$.

\paragraph{A strictly concave polynomial.}
On the real symmetric mean-zero subspace consider
\[
 \Psi(h)=\mathcal J(1+h)-\mathcal S(1+\|h\|_2^2)^2 .
\]
On $\|h\|_2\le.2$ its second derivative in every unit direction
is at most
\[
 2(.042)+6(.123)(.2)+12(.083)(.2)^2-1/3<-.06
\]
by the coefficient estimates. All nonnegative maximizers give
zeros $h=f/m-1$ in this ball. Since $\Psi\le0$, there can be only
one. The change of coordinates $h\mapsto(1+h)/\|1+h\|_2$ is a
smooth chart on the positive-mean hemisphere, and the factor
$(1+\|h\|_2^2)^2$ in the deficit is positive. Thus the real
symmetric constrained Hessian is strictly negative as well.

\paragraph{Analytic dependence on the weight exponent.}
For $3/4\le p<1$ strict negativity follows from
Theorem~\ref{thm:power-concave}. For $p\ge1$ this is
Lemma~\ref{lem:power-linearization}. In each case the Hessian on the real symmetric tangent
space is a negative multiple of the identity plus a compact
operator, by the square-integrable kernels there. It is consequently
invertible. The map $p\mapsto s^p$ is analytic into $L^1(0,1)$ for
$p>-1$, by the integrated absolute exponential series.
The quartic objective depends continuously and linearly on the
weight in this norm by Cauchy--Schwarz. Fix $p_0\ge0$. In a sphere
chart around $u_{p_0}$ the gradient therefore has a unique local
analytic branch of zeros by the implicit function theorem.
If $p_j\to p_0$ with $p_j\ge0$, uniform convergence of the objectives
on the sphere makes $u_{p_j}$ a maximizing sequence at $p_0$.
Compactness and uniqueness force $u_{p_j}\to u_{p_0}$ in norm,
so the branch contains the maximizers. Substitution gives analyticity
of $S_p$ as well, including local continuation through zero.

\paragraph{Null directions of the complex Hessian.}
On the complex tangent space the real and imaginary parts decouple
by conjugation, and reflection also separates the real sectors.
For a real antisymmetric direction $k$ the correlation differential
vanishes by reflection. Its quadratic deficit is
$2\langle k,S_p k-K_{u_p}*k\rangle$, strictly positive for $k\ne0$
since dividing by the positive eigenfunction writes the form as
an integral of squared differences of $k/u_p$ against the strictly
positive off-diagonal kernel times $u_p(x)u_p(y)$. For the imaginary directions the variance identity in
Proposition~\ref{prop:power-order} holds verbatim for $p\ge0$,
since the weight is positive at all interior lags. Thus a null
direction $ik$ satisfies, with $\psi=k/u_p$,
$\psi(x+s)-\psi(x)=c(s)$ for almost every $s$ and almost every
$x\in(0,1-s)$. Convolve $\psi$ with a smooth approximate identity
supported in $(-\epsilon,\epsilon)$ on the interior interval
$(\epsilon,1-\epsilon)$. For almost every such $s$, the same
increment identity holds for all pairs in that interval.
Differentiating in $x$ and using continuity in $s$ shows that
the derivative of the convolution is constant there. Passing
to the $L^2$ limit on compact subintervals makes $\psi$ affine.
Conversely all affine $\psi$ give zero variance. Hence the only
null directions are spanned over the reals by $iu_p,ixu_p$.
As above the quadratic deficit is a positive multiple of the
identity plus a compact form. Its gap on the tangent complement
of these directions is uniform on compact parameter intervals by
operator-norm continuity of the Hessians and of the orthogonal
projections removing $u_p,iu_p,ixu_p$ in the real Hilbert space.

\paragraph{From a local gap to uniform stability.}
For a unit $f$ near the orbit, choose a nearest phase and modulation.
They exist by maximizing the modulus of the Fourier transform of
$f u_p$, which tends to zero at infinity. After undoing them the
difference from $u_p$ is orthogonal to the two phase directions,
and its real radial component equals minus half its squared norm.
Taylor expansion with the uniform gap gives the claimed inequality
in a uniform neighborhood, since the quartic coefficients are
uniformly bounded. If the bound failed away from that neighborhood,
pass to a convergent parameter subsequence. Uniform convergence of
the objectives would give a maximizing sequence at the limiting
parameter. For such a sequence $f_n$, Plancherel gives
$\int |\widehat f_n|^2=1$ and
$2J_p(f_n)\le\int |\widehat f_n|^4\le\sup|\widehat f_n|^2$.
After modulation and constant phase, its integrals are bounded
away from zero on the positive real axis. A weakly convergent
subsequence therefore has nonzero limit, and the splitting
argument of Theorem~\ref{thm:power-comparison} applies to complex
inputs as well. This gives strong convergence to a maximizer.
The phase description and continuity of $u_p$ force the distances
to tend to zero, a contradiction.
\end{proof}

\section{The large-power limit and the loss of phase stability}
\label{sec:power-large}

At lag $1-s/p$ the autocorrelation pairs $x=y/p$ with
$x+1-s/p=1-(s-y)/p$, where $0\le y\le s$. For fixed $s$ the
weight tends to $e^{-s}$, and the two distances from the endpoints,
measured in units of $1/p$, add to $s$. This explains the
convolution on the half-line below. It also suggests a source of
instability. Multiplying the two halves of $f$ by independent
constant phases multiplies the correlation at every lag above
$1/2$ by a single phase factor. Only shorter lags can detect the
change in relative phase through the modulus of the correlation.

Recall that $\gamma_p$ is the largest constant for which
$1-J_p(f)/S_p\ge\gamma_p\operatorname{dist}_p(f)^2$ for all
complex unit functions $f$.

\begin{samepage}
\begin{theorem}[Endpoint concentration and nonnegative stability]\label{thm:power-large}
On $L^2(\mathbb R_+)$ with zero extension put
\[
 I(v)=\int_0^\infty e^{-s}|(v*v)(s)|^2\,ds,\qquad
 M=\sup_{\|v\|_2=1}I(v).
\]
There is a unique nonnegative unit maximizer $u_\infty$ of $I$.
As $p\to\infty$,
\[
 4p S_p\longrightarrow M,\qquad
 v_p(y):=\sqrt{2/p}\,u_p(y/p)\mathbf1_{[0,p/2]}(y)
     \longrightarrow u_\infty(y)\quad\text{in }L^2(\mathbb R_+).
\]
The convergence also holds uniformly on each compact interval,
and $\|u_p\|_\infty=O(\sqrt p)$.
The limiting profile satisfies $\log u_\infty(y)=-y\log_2 y+O(y)$
as $y\to\infty$.
There is $c>0$ such that for every $p\ge0$ and every nonnegative
unit $f$,
\[
 1-J_p(f)/S_p\ge c\|f-u_p\|_2^2 .
\]
\end{theorem}
\end{samepage}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/endpoint_concentration.png}
\caption{Endpoint concentration for $p=1,2,8,32$. The left panel
shows the profiles on $[0,1]$. The right panel magnifies the left
endpoint using $v_p$, omitting the zero extensions. Dots mark
$y=p/2$ when visible. By symmetry $\|v_p\|_2=1$. The constant
$u_1=1$ is exact. The other curves are numerical approximations
from normalized Euler iteration starting at one, with composite
trapezoidal quadrature on $8192$ intervals. They illustrate the
scaling in Theorem~\ref{thm:power-large} without certifying maximality.}
\label{fig:endpoint-concentration}
\end{figure}

The endpoint scale in Figure~\ref{fig:endpoint-concentration}
determines the mass at each end and gives a uniform quadratic
bound for changes of amplitude. To compare phases we shall need
the size of $u_p$ all the way to the midpoint. After proving
Theorem~\ref{thm:power-large} we refine the half-line tail estimate,
transfer it to the full interval and show how the midpoint value
controls arbitrary phases.

\begin{proof}
\emph{Compactness and the endpoint value on the half-line.}
We have $0<M\le1$ by convolution Cauchy--Schwarz and a positive
trial. Every nonnegative maximizing sequence has a strongly
convergent subsequence. Indeed its weak limit after extraction
cannot vanish since $I(v)\le(\int_0^\infty e^{-x}v(x)\,dx)^2$
for nonnegative unit $v$. The splitting argument of
Theorem~\ref{thm:power-comparison} applies. Mixed convolution with
a fixed factor into $L^2(e^{-s}ds)$ is Hilbert--Schmidt, and
weak convergence of the residual self-convolutions to zero follows
by testing first against bounded compactly supported lag functions,
whose kernels at $x+y$ are square integrable, then by density.

Write $b_v=v*v$ and
$K_v h(x)=\int_0^\infty e^{-x-y} b_v(x+y)h(y)\,dy$ for real inputs.
Every nonnegative maximizer satisfies $Mv=K_v v$, is continuous,
and is bounded by $C e^{-x}$. Positivity on an open interval $A$
propagates to $(A+A-A)\cap\mathbb R_+$ by the equation, hence to
the whole half-line including zero. We record the regularity details.
With $\mu$ the modulus of $v$ on the half-line and $\omega$ that
of $b_v$ on the line, smooth compactly supported approximation of
one factor in $L^1$ to error $\epsilon$ gives
$\omega(h)\le C_\epsilon h+\epsilon\mu(h)$ as in
Theorem~\ref{thm:power-comparison}, with one endpoint jump.
The equation gives $M\mu(h)\le C(h+\omega(h))$. Absorption gives
Lipschitz continuity, then differentiation of the kernel gives
$v\in C^1$ with $|v'|\le C e^{-x}$ by continuity of translations
of the integrable kernel derivative. Since
$b_v'=v'*v+v(0)v$, integration by parts gives
\[
 \langle v',K_v v\rangle=I(v)/2-v(0)(K_v v)(0).
\]
This identity holds for any real $C^1$ input with exponential
decay of the function and derivative. At a maximizer it gives
$v(0)^2=1$.

\paragraph{Uniqueness and the real second variation.}
As in Theorem~\ref{thm:power-comparison}, the common endpoint
value lets us differentiate the difference of the Euler equations
without a boundary term.
For two such maximizers $u,v$ let $a=(u+v)/2$, $h=(u-v)/2$,
$c=(b_u-b_v)/2=2a*h$ and $\bar K=(K_u+K_v)/2$.
The imaginary quadratic deficit at $u$ is
\[
 D_u(ik)=2\langle k,(M+K_u)k\rangle
              -4\int_0^\infty e^{-s}(u*k)^2\,ds\ge0
\]
by expansion, since taking absolute values increases $I$.
Subtract the equations, differentiate and pair with $2h'$.
The derivative of $\bar K h$ is $-\bar K h'$ since $h(0)=0$,
and $c'=2a*h'$. Thus
\[
 2\langle h',(M+\bar K)h'\rangle
 =\int_0^\infty (e^{-s}c)'c'\,ds
 =\int_0^\infty e^{-s}[(c')^2-c^2/2]\,ds .
\]
Averaging the imaginary deficits gives
$0\le-\int_0^\infty e^{-s}[c^2/2+4(h*h')^2]\,ds$.
Thus $c=0$ and $a*h=0$, forcing $h=0$ by Laplace transformation.

The real constrained Hessian at $u_\infty$ has a gap. Indeed a null
tangent direction $k$ satisfies $D(K_v v)|_{v=u_\infty}[k]=Mk$ by
homogeneity and self-adjointness. It is $C^1$ with exponential
decay of both $k,k'$ by this equation. For the term with kernel
$e^{-s}(2u_\infty*k)(s)$ use
$(u_\infty*k)'=u_\infty'*k+u_\infty(0)k$ in $L^2$ and
Cauchy--Schwarz against $u_\infty$. Differentiating the preceding
integration-by-parts identity gives
$-Mu_\infty(0)k(0)=-2Mu_\infty(0)k(0)$, so $k(0)=0$.
The same differentiated comparison for the linearized equation,
with $a=u_\infty$, $h=k$, $c=2u_\infty*k$ and
$\bar K=K_{u_\infty}$, now gives
$0\le D_{u_\infty}(ik')=-\int_0^\infty e^{-s}c^2\,ds/2$.
Again $k=0$. Compactness of the linearization by the two
Hilbert--Schmidt bounds gives the gap.

\paragraph{Passing to the two ends.}
For real $f$ rescale the two halves of the interval separately. Put
\[
 g(y)=p^{-1/2}f(y/p),\qquad h(y)=p^{-1/2}f(1-y/p)
 \qquad (0\le y\le p/2)
\]
and extend both functions by zero. This preserves the squared norm,
$\|g\|_2^2+\|h\|_2^2=\|f\|_2^2$. Uniformly on the unit ball,
\[
 pJ_p(f)=\int_0^\infty e^{-s}|(g*h)(s)|^2\,ds+O(p^{-1}).
\]
Indeed for lags $1-s/p\ge1/2$ the correlation equals $g*h(s)$.
The discarded lags cost $O(2^{-p})$, and
$\int_0^\infty[e^{-s}-(1-s/p)_+^p]\,ds=1/(p+1)$.
By polarization the same approximation holds for the first two
derivatives on the pair subspace.

Denote the limiting quartic by $F(g,h)$. Fourier Cauchy--Schwarz
on the factors $e^{-x/2}g,e^{-x/2}h$ gives
$F(g,h)\le\sqrt{I(g)I(h)}\le M\|g\|^2\|h\|^2\le M/4$.
For nonnegative maximizing sequences both norms therefore tend
to $1/\sqrt2$, and the scalar compactness and uniqueness just
proved give convergence to $(u_\infty,u_\infty)/\sqrt2$.
Conversely, truncating this pair at $p/2$ and renormalizing gives
$\liminf pS_p\ge M/4$. Thus $pS_p\to M/4$, and by symmetry the
pair for $u_p$ is $(v_p,v_p)/\sqrt2$, proving the profile limit.

The real constrained Hessian at this pair has a gap on symmetric
directions by the scalar result. In antisymmetric directions
$(k,-k)/\sqrt2$ its quadratic deficit is
$\langle k,(M+K_{u_\infty})k\rangle/2$ by expansion. This has a
gap by compactness and strict positivity of the kernel. Indeed
the Euler equation gives
\[
 \begin{aligned}
 \frac12\langle k,(M+K_{u_\infty})k\rangle
 &=\frac14\iint_{\mathbb R_+^2}
 \left(\frac{k(x)}{u_\infty(x)}+\frac{k(y)}{u_\infty(y)}\right)^2
 \,d\nu(x,y),\\
 d\nu(x,y)&=e^{-x-y}b_{u_\infty}(x+y)u_\infty(x)u_\infty(y)\,dx\,dy .
 \end{aligned}
\]
The integral can vanish only for $k=0$.
The two sectors decouple by exchange. Convergence of the maximizing
pairs and the derivative estimates thus transfer a uniform gap
to the finite-$p$ tangent spaces for $pJ_p$ (project a unit tangent
vector onto the limiting tangent space at cost $o(1)$).
Uniform Taylor expansion gives quadratic stability near the
maximizing pairs. Away from them it follows by contradiction from
the same compactness for nonnegative near-maximizing pairs.
Theorem~\ref{thm:power-all} covers bounded powers.

\paragraph{Uniform convergence at the ends.}
Put $U(x)=u_p(x)/\sqrt p$.
Since $a_{u_p}\le1$ and $\int_0^1 |x-y|^{2p}\,dy\le1/(2p+1)$,
Cauchy--Schwarz in the Euler equation gives
$2S_p\sqrt p\,U(x)\le(2p+1)^{-1/2}$. Thus $U\le C$.

We now upgrade $v_p\to u_\infty$ to uniform convergence on
compact intervals. For $0\le R\le p/2$, symmetry and the change
of variable $t\mapsto t/p$ give the exact identity
\[
 a_{u_p}(1-R/p)=\frac12\int_0^R v_p(t)v_p(R-t)\,dt .
\]
At $x=z/p$ with $z$ bounded, the lags below $1/2$ contribute
$O(\sqrt p\,2^{-p})$ to $4pS_p v_p(z)$ by Cauchy--Schwarz.
For the remaining lags the other point is $1-y/p$, so $R=z+y$.
The preceding identity turns their contribution into
\[
 \int_0^{p/2-z}(1-(z+y)/p)^p (v_p*v_p)(z+y) v_p(y)\,dy .
\]
The convolutions converge uniformly with error at most
$2\|v_p-u_\infty\|_2$. The part $y>T$ is bounded by
$\|e^{-y}\|_{L^2(T,\infty)}$ uniformly in $z$. On $[0,T]$ the
power converges uniformly to $e^{-z-y}$ and $v_p$ converges in
$L^1$. Thus the integral tends locally uniformly to
$(K_{u_\infty}u_\infty)(z)=M u_\infty(z)$. Since $4pS_p\to M>0$,
this proves the claimed convergence.

\paragraph{A first estimate of the half-line tail.}
Write $v=u_\infty$, $b=v*v$. In the equation
\begin{equation}\label{eq:halfline-euler}
 Mv(x)=\int_x^\infty e^{-u}b(u)v(u-x)\,du
\end{equation}
each convolution splits a distance $u$ between two inputs. To
bound $v$ below we keep splits close to the midpoint. Set
$m(R)=\min_{0\le x\le R}v(x)$. For $2\le x\le R$, restrict to
$x\le u\le x+1$ and to $|t-u/2|\le1/2$ in $b(u)$.
Then $v(u-x)\ge m(1)>0$ and both $t$ and $u-t$ are at most
$R/2+1$. Decreasing the constant to include $x<2$, we get
\[
 m(R)\ge c e^{-R}m(R/2+1)^2\qquad (R\ge4).
\]
Iterate at $R_j=2+(R-2)2^{-j}$ up to the first $j_*$ with
$R_{j_*}\le4$. Since $j_*=\log_2 R+O(1)$,
$2^{j_*}=O(R)$ and $\sum_{j<j_*}2^j R_j=R\log_2 R+O(R)$, we get
$-\log m(R)\le R\log_2 R+O(R)$.

For the other direction introduce the Laplace transform
$\mathcal F(s)=\int_0^\infty e^{sx}v(x)\,dx$.
By $v(x)\le Ce^{-x}$ it is finite for $s<1$. Integrate
\eqref{eq:halfline-euler} against $e^{sx}$ and extend the inner
integral in $y=u-x$ from $[0,u]$ to $[0,\infty)$. Positivity gives
\[
 M\mathcal F(s)\le \mathcal F(s-1)^2\mathcal F(-s)\qquad(s\ge0).
\]
This proves finiteness at all real arguments by induction. Since
$\mathcal F(-s)\le \mathcal F(0)$ for $s\ge0$, iteration gives
$\log\mathcal F(s)\le C2^s$ there. For $x>1$ take $s=\log_2 x$
in the pointwise bound
\[
 Mv(x)\le\|v\|_\infty e^{-sx}
       \int_0^\infty e^{(s-1)u}b(u)\,du
       =\|v\|_\infty e^{-sx}\mathcal F(s-1)^2 .
\]
This yields $\log v(x)\le -x\log_2 x+O(x)$ as required.
\end{proof}

\subsection{The linear correction in the half-line tail}
\label{sec:dyadic-tail}

We keep $v=u_\infty$, $b=v*v$ and $\mathcal F$ from the preceding
proof. Here $\log$ denotes the natural logarithm. The leading
term in the logarithmic tail came from repeated halving. We now
determine the term that can depend on the fractional part of
$\log_2 x$.

\begin{theorem}[Laplace transform and tail]\label{thm:periodic-tilt}
Put $L(s)=\log \mathcal F(s)$ for real $s$.
The limit
\[
 H(s)=\lim_{n\to\infty}2^{-n}L(s+n)
\]
exists in $C^2$ on compact intervals. It is positive and convex,
and $H(s+1)=2H(s)$. Its convex conjugate
$I_*(x)=\sup_s(sx-H(s))$ for $x\ge0$ satisfies $I_*(0)=0$ and
\[
 I_*(2x)=2I_*(x)+2x,\qquad
 I_*(x)=x\log_2 x+xP(\log_2 x)\quad(x>0)
\]
for a continuous one-periodic function $P$. As $x\to\infty$,
\[
 \log v(x)=-I_*(x)+O(\sqrt x\log x).
\]
The function $P$ is determined by $H$ and $H$ by $P$.
\end{theorem}
\begin{proof}
The half-line Euler equation and the endpoint and tail estimates
of Theorem~\ref{thm:power-large} give
\[
 Mv(x)=\int_x^\infty e^{-u}b(u)v(u-x)\,du,\quad
 v(0)=1,\quad \log v(x)=-x\log_2 x+O(1+x).
\]
The continuous positive $v$ is Lipschitz and $0\le b\le1$.
The tail bound makes $\mathcal F$ entire. For large positive
$s$, $L(s)\asymp 2^s$. Indeed on
$[c2^s,2c2^s]$ for fixed sufficiently small $c>0$ the integrand
is at least $\exp(c2^s)$. On $[0,C2^s]$ its logarithm is bounded
above by $O(2^s)$ by maximizing $sx-x\log_2 x+O(1+x)$,
and past $C2^s$ the integrand is at most $e^{-x}$ for large fixed $C$.
The same split yields $\mathcal F^{(j)}(s)/\mathcal F(s)=O(2^{js})$ for $j=1,2$.

Integrating the equation against $e^{sx}$ and completing the
inner integral in $y=u-x$ gives
\[
 \begin{aligned}
 M \mathcal F(s)&=\mathcal F(s-1)^2 \mathcal F(-s)-T(s),\\
 T(s)&=\int_0^\infty e^{-u} b(u)
     \int_u^\infty e^{-s(y-u)}v(y)\,dy\,du .
 \end{aligned}
\]
For $0\le j\le2$, $T^{(j)}(s)$ and $\mathcal F^{(j)}(-s)$ are
$O(s^{-1-j})$ as $s\to+\infty$, by boundedness of $v$.
Also $\mathcal F(-s)=1/s+O(s^{-2})$ by Lipschitz continuity.
Thus $T(s)/(\mathcal F(s-1)^2\mathcal F(-s))$ and its first two derivatives are
$O(\exp(-c_0 2^s))$ for some $c_0>0$, using the moment bounds.
For $r(s)=L(s)-2L(s-1)$ this proves
\[
 r(s)=-\log(Ms)+O(1/s),\quad r'(s)=O(1/s),\quad r''(s)=O(1/s^2).
\]
Telescoping gives the locally $C^2$ convergent series
$H(s)=L(s)+\sum_{j\ge1}2^{-j}r(s+j)$.
The growth bounds give positivity and the limit gives convexity
and scaling. Consequently $H'(s)\asymp 2^s$ on the whole line,
by the two adjacent unit secants, and $H''(s)=O(2^s)$.
For large $s$ the series gives
$L(s)=H(s)+O(\log s)$, $L'(s)=H'(s)+O(1/s)$ and
$L''(s)=O(2^s)$.

For $x>0$ the supremum defining $I_*$ is attained where $H'(s)=x$,
so every maximizing slope equals $\log_2 x+O(1)$.
This also gives the same bound on all subgradients, by convex
duality. The conjugate is strictly convex, since a common
supporting slope at two positive arguments would assign two
different values to $H'$ there. The scaling identity follows
by shifting $s$ by one. It gives the representation by $P$,
continuity at zero and, by convex duality, recovery of $H$ from $P$.

For $H'(s)=x$ the Euler equation bounds $Mv(x)$ by
$\|v\|_\infty\exp(-sx+2L(s-1))$, yielding the upper estimate.
For the reverse inequality choose $s$ by
$2L'(s-1)=x+A\sqrt x$ with $A$ a large fixed constant.
Such $s$ exists for large $x$ since $L'$ is continuous and
unbounded above. Again $s=\log_2 x+O(1)$ by the estimate for
$L'(s-1)$. Under the probability density
$e^{(s-1)u}b(u)/\mathcal F(s-1)^2$ the mean is $x+A\sqrt x$ and the
variance is $2L''(s-1)\le Cx$ for $x\ge A^2$ sufficiently large,
with $C$ independent of $A$ since $2^s\asymp x$.
For $A^2>2C$, at least half the mass lies in
$[x,x+2A\sqrt x]$. There
$e^{-s(u-x)}v(u-x)\ge\exp(-C_A\sqrt x\log x)$ by the
half-line tail bound and positivity on compact intervals.
Restrict the Euler integral to this interval and use
$2L(s-1)-sx\ge-I_*(x)-O(\log s)$. This proves the lower estimate.
\end{proof}

\begin{proposition}[Strict oscillation]\label{prop:strict-dyadic}
The functions $H$ and $P$ of Theorem~\ref{thm:periodic-tilt} are real
analytic, $H''>0$ on $\R$, and $P$ is nonconstant.
\end{proposition}
\begin{proof}
The small term $T$ in the transform identity is essential here.
On the real ray the relative contribution of $T$ decays faster
than every exponential. If $P$ were constant, we
could move to a horizontal line on which the leading exponential
has modulus one. There the contribution of $T$ would be visible
at frequencies $2^j$, and second differences would contradict
analyticity across the line.

\paragraph{Normalizing the transform.}
Write $z=s+it$ and $a=\pi/(2\log 2)$. Uniformly for $s\ge s_0$
large and $|t|\le a+1$ we have
\[
 \mathcal F(-z)=1/z+O(s^{-2}),\qquad T(z)=M/z+O(s^{-2}).
\]
The defining integral of $T$ is holomorphic for $s>0$ by
absolute convergence, so the transform identity extends there.
In its inner integral replace $v(y)$ by $v(u)$.
The error follows by Lipschitz continuity, and the leading
coefficient is $M$ by the Euler equation at zero. Put
\[
 B(z)=\exp\left(\sum_{j\ge1}2^{-j}\log
                   \frac{M}{\mathcal F(-z-j)}\right),\qquad
 A(z)=\frac{\mathcal F(z)}{B(z)},\qquad d(z)=\frac{T(z)}{MB(z)} .
\]
Principal logarithms apply and the series converges locally
uniformly. Since $|\log(z+j)-\log z|\le j/s$, we get
$B(z)=Mz(1+O(s^{-1}))$. Shifting the sum by one gives
$B(z+1)=B(z)^2\mathcal F(-z-1)/M$. Thus
\[
 A(z+1)=A(z)^2-d(z+1),\qquad d(z)=1/(Mz^2)+O(s^{-3}).
\]
On the real ray $A(s)\to\infty$ and
$2^{-n}\log A(s+n)\to H(s)$. Telescoping gives
\begin{equation}\label{eq:tilt-telescope}
 \log A(s)-H(s)=\sum_{j\ge1}2^{-j}\log
        \left(1+\frac{d(s+j)}{A(s+j)}\right)=O(s^{-2}).
\end{equation}
In a small complex disk about each sufficiently large $s$,
$\Rea A(z)>3$. The recursion gives $|A(z+j)|>3$ for all $j\ge1$
since $|d|<1$. The sum in \eqref{eq:tilt-telescope} therefore
extends holomorphically to this disk by uniform convergence.
This proves real analyticity of $H$ there and hence everywhere
by scaling.

For $r(s)=L(s)-2L(s-1)$ we have $r''(s)=1/s^2+O(s^{-3})$.
Indeed $\mathcal F^{(k)}(-s)=k!/s^{k+1}+O(s^{-k-2})$ for
$0\le k\le2$ by Lipschitz continuity, and the relative error
from $T$ and its first two derivatives decays faster than any
power of $1/s$. Thus
$H''(s)=L''(s)+\sum_{j\ge1}2^{-j}r''(s+j)>0$
for large $s$ by convexity of $L$, and again scaling suffices.
Since $I_*'=(H')^{-1}$ on $(0,\infty)$, the analytic inverse
function theorem gives real analyticity of $I_*$ and of $P$.

\paragraph{Extending to the edge of the strip.}
If $P$ were constant, taking the convex conjugate of $I_*$
would give $H(s)=c2^s$ for some $c>0$. Put $U(z)=c2^z$.
On the closed strip $s\ge s_0$, $|t|\le a$, we have $\Rea U\ge0$.
There is a unique continuous function $E$ in the unit ball of the
supremum norm, holomorphic in the interior, satisfying
\[
 E(z)=\sum_{j\ge1}2^{-j}\log\left(
       1+d(z+j)e^{-U(z+j)-E(z+j)}\right).
\]
Indeed the right side and its Lipschitz constant on that ball
are $O(s_0^{-2})$, giving a contraction for large $s_0$.
In particular $E(z)=O(s^{-2})$. By \eqref{eq:tilt-telescope}
the function $\log A(s)-U(s)$ solves the same equation on the
real ray. Uniqueness for the contraction there gives
$E(s)=\log A(s)-U(s)$. Hence $A=\exp(U+E)$ throughout the
closed strip by the identity theorem and continuity.

\paragraph{Second differences on the upper edge.}
Write $z(y)=\log_2(y/c)+ia$, so $U(z(y))=iy$. Work on a small
closed interval about $y_0=2\pi m$ for a fixed integer $m$ large
enough that $\Rea z(y)>s_0$. Set $A_j(y)=A(z(y)+j)$ and
$d_j(y)=d(z(y)+j)$. Although the contraction gives only continuity
at the edge, the function $g(y)=E(z(y))$ is real analytic there.
Indeed $A$ is holomorphic in the wider strip $|t|<a+1$, and
$|E|<1$ identifies $g$ with the principal logarithm of
$A_0(y)e^{-iy}$.
Yet $A_j=e^{i2^j y}(1+O(j^{-2}))$ gives uniformly on this interval
\[
 g=\sum_{j\ge1}2^{-j} f_j,\qquad
 f_j=\log(1+d_j/A_j)=\frac{e^{-i2^j y}}{Mj^2}+O(j^{-3}).
\]
We also have $\|f_j''\|_\infty=O(4^j/j^2)$. Indeed $d_j$ and
its first two derivatives are $O(j^{-2})$ by Cauchy's estimates
in the wider strip. Differentiating $A_{j+1}=A_j^2-d_{j+1}$
gives $A_j'=O(2^j)$, since
$\prod_{j\ge1}\max(1,\|A_j\|_\infty)<\infty$.
A second differentiation gives $A_j''=O(4^j)$, as the
inhomogeneous term $2(A_j')^2-d_{j+1}''$ is $O(4^j)$.
The asserted estimate follows by the chain rule.

Choose $h=\pi2^{-N}$ so that the leading oscillation in $f_N$
changes sign while those in $f_j$ for $j>N$ complete whole periods.
Write $\Delta_h g=g(y_0+h)+g(y_0-h)-2g(y_0)$.
Reindexing by $l=j-N$ gives
\[
 \lim_{N\to\infty}N^2 2^N\Delta_h g
 =\frac2M\sum_{l\in\mathbb Z}2^{-l}\big(\cos(\pi2^l)-1\big)<0.
\]
Indeed each fixed term has this limit since $e^{i2^jy_0}=1$.
For $l\ge0$ the scaled terms are $O(2^{-l})$ by the bound on
$f_j$. For $l<0$ they are $O((1+|l|)^2 2^l)$ by the second
derivative estimate and $N/j\le1+|l|$. Thus dominated convergence
applies, and the term $l=0$ is strictly negative. This contradicts
$\Delta_h g=O(h^2)$.
\end{proof}

\subsection{The profile between the two ends}
The passage to distances of order $p$ requires a further term.
For $0\le z\le1/2$ write
\[
 \ell(z)=-\log(1-z),\qquad
 G(z)=\sum_{j\ge0}2^j\big(\ell(2^{-j}z)-2^{-j}z\big).
\]
The series and its first two derivatives converge uniformly.
In particular $G$ is increasing and strictly convex,
$G(0)=G'(0)=0$ and $G(z)-2G(z/2)=\ell(z)-z$.

\begin{theorem}[Full interval estimate]\label{thm:macro-profile}
Let $U(x)=u_p(x)/\sqrt p$, $d(x)=\min(x,1-x)$ and $Z=pd(x)$.
Uniformly for $0\le x\le1$ as $p\to\infty$,
\[
 \log U(x)=-I_*(Z)-pG(d(x))+o(p).
\]
In fact the error is $o(Z)$ whenever $p\to\infty$ and $Z\to\infty$.
In particular, with $0\log 0=0$,
\begin{equation}\label{eq:power-tail-law}
 \log U(x)=-Z\log_2 Z+O(1+Z)=-d(x)p\log_2 p+O(p).
\end{equation}
\end{theorem}
\begin{proof}
Put $K_p(T)=I_*(T)+pG(T/p)$ on $[0,p/2]$. The key identity is
\[
 K_p(T)-2K_p(T/2)=p\ell(T/p).
\]
Thus splitting $T$ equally pays exactly for the factor $(1-T/p)^p$
in the Euler equation. We perturb $K_p$ by a linear term, which
cancels under this split, and a square-root term, which leaves
enough room to control nearby splits.
Theorem~\ref{thm:power-large} gives a uniform
bound on $U$, locally uniform convergence $U(T/p)\to v(T)/\sqrt2$
and $4pS_p\to M>0$. With $s=|x-y|$ the Euler equation reads
\[
 U(x)=\frac{p}{2S_p}
 \int_0^1\int_0^{1-s}s^p U(y)U(t)U(t+s)\,dt\,dy .
\]
Fix $0<\epsilon<1$ and put $a(T)=\sqrt{1+T}-1$.

\paragraph{Lower estimate.}
For all sufficiently large $T$ up to $p/2$ we claim
\[
 U(T/p)\ge \exp\big(-K_p(T)-\epsilon T+a(T)\big).
\]
First take $R$ large enough that on $[R,3R]$ the term
$\epsilon T$ dominates $a(T)$ and the $O(\sqrt T\log T)$ error
of Theorem~\ref{thm:periodic-tilt}. Then take $p\ge6R$ sufficiently
large. The claim holds on this initial interval by positivity of
$v$, compact convergence and $pG(T/p)=O_R(1/p)$.
To propagate the estimate take $x=T/p$, $y=1-h/p$ for
$0\le h\le1$, and $|pt-(T+h)/2|\le1/2$.
The scaled correlation distances are $(T+h)/2\pm r$ with
$|r|\le1/2$, both within one of $T/2$. Here $U(y)$ is bounded below and
$s^p\ge c\exp(-p\ell(T/p))$ by the bounded derivative of $\ell$
up to $1/2+1/p$ for large $p$. The rectangle in $(h,r)$
has unit area and the change of variables has Jacobian $p^{-2}$,
leaving the prefactor $1/(2pS_p)\to2/M$.
On the two inputs the value of $K_p$ differs from $K_p(T/2)$
by $O(\log T)$ by the slope estimates and boundedness of $G'$.
Thus if the claim holds on $[R,L]$ with $L\ge3R$, it holds
up to $\min(2L-2,p/2)$. Indeed for $L\le T\le\min(2L-2,p/2)$
both inputs lie in $[R,L]$. Their linear penalty is
$\epsilon(T+h)\le\epsilon T+1$, and the gain
$2a(T/2)-a(T)\asymp\sqrt T$ absorbs all $O(\log T)$ costs.
This proves the claim by induction.

\paragraph{Upper estimate.}
Set $B(T)=K_p(T)-\epsilon T+a(T)$. Seek
$U(x)\le C_\epsilon\exp(-\lambda B(Z))$ by increasing
$\lambda$ from zero to one. Choose a fixed $C_\epsilon$ strictly
above the uniform supremum bound and above
\[
 \sup_{T\ge0} \frac{v(T)}{\sqrt2}
       \exp\big(\max(0,I_*(T)-\epsilon T+a(T))\big),
\]
finite by Theorem~\ref{thm:periodic-tilt}.
For each fixed $p$ the maximum over $x$ of $U(x)\exp(\lambda B(Z))$
is continuous in $\lambda$ and starts below $C_\epsilon$.
Suppose there is a first contact along a sequence $p\to\infty$.
At any contact point $x$ we must have $Z\to\infty$, since on
bounded $Z$ the limiting bound is strict uniformly for
$0\le\lambda\le1$. Put $z=Z/p$ and write
\[
 D=B(Z)-B(pd(y))-B(pd(t))-B(pd(t+s)).
\]
Use the contact equality at $x$ and the upper bound at each of
the other three arguments in the Euler equation. This yields
$1\le C C_\epsilon^2 p^2\iint s^p e^{\lambda D}\,dt\,dy$.
By the slope bound for $I_*$, $B$ increases above a fixed threshold
and is uniformly bounded on fixed compact intervals. Thus
$B(T)\ge B(R)-O(1)$ for $T\ge R\ge0$ in its domain.

\paragraph{Pairs on opposite halves.}
If $t\le1/2\le t+s$, their two scaled distances sum to
$W=p(1-s)\ge Z$. For all sufficiently large $W$ and $0\le T\le W$
with both inputs in $[0,p/2]$ we have
\[
 B(T)+B(W-T)\ge 2K_p(W/2)-\epsilon W+a(W)+c\sqrt W .
\]
Indeed on $[W/4,3W/4]$ the square-root terms alone give the gain,
using convexity of $K_p$. Outside this range $a$ is subadditive
and the midpoint gap for $I_*$ is at least $c'W$.
For the latter assertion rescale $W$ dyadically into $[1,2]$,
where strict convexity gives a positive minimum away from the
middle. The linear terms in the scaling identity cancel.
As $2K_p(W/2)-\epsilon W+a(W)$ increases for $W$ large, this
implies
\[
 \lambda D\le p\ell(z)-c_0\sqrt Z
\]
for large $Z$, with a smaller $c_0>0$, since the right side is
positive. The integration length in $t$ is at most $W/p$,
and there are at most two branches of $y$ at fixed $s$.
Using $s^p\le \exp(-p\ell(z)-(W-Z))$ bounds this part by
\[
 C_\epsilon' e^{-c_0\sqrt Z}\int_Z^\infty W e^{-(W-Z)}\,dW
 =C_\epsilon'(1+Z)e^{-c_0\sqrt Z}.
\]

\paragraph{Pairs on one half.}
Now $s\le1/2$ and one of the two distances is at least $s$.
If $s\ge z$, eventual monotonicity gives $D\le O(1)$.
For $s<z$ use also $d(y)\ge z-s$. Replacing either large
distance by its lower bound costs at most $O(1)$ in the upper
estimate for $D$, since $B$ is uniformly bounded on fixed
compact intervals. Convexity of $I_*$ gives
\[
 \begin{aligned}
 D&\le K_p(Z)-K_p(ps)-K_p(Z-ps)+O(\sqrt p)\\
  &\le p\big(z+G(z)-G(s)-G(z-s)\big)+O(\sqrt p).
 \end{aligned}
\]
The bracket is nonnegative by convexity and $G(0)=0$, so this
also bounds $\lambda D$. It is at most $\ell(z)\le\log 2$
with equality at $\log 2$ requiring $z=1/2$ and $s=z/2$.
But $-\log s\ge\log 2$ with equality only at $s=1/2$.
Compactness away from $s=0$, and divergence there, give a fixed
positive gap. Hence the contribution is exponentially small,
even with the factor $p^2$. Both estimates contradict contact.

The upper estimate at $\lambda=1$ and the lower estimate give a
uniform error bounded by $\epsilon Z+O_\epsilon(1)$, using
compact convergence on the initial bounded region. Letting
$\epsilon\downarrow0$ proves both little-oh estimates. Finally
\eqref{eq:power-tail-law} follows from the boundedness of $P$
and $G(z)=O(z^2)$.
\end{proof}

\subsection{The cost of a relative phase at the midpoint}\label{sec:dyadic-phase}

The macroscopic estimate determines the exponential scale of the
optimal complex stability constant. The important comparison is
with a weighted average over the second pair of points at a given
lag. Taking the smallest weight on both pairs would lose a term
of order $p$ in the logarithm.

\begin{theorem}[Oscillations in the phase stability constant]\label{thm:dyadic-phase}
Let $Q(t)=1-P(t)-2G(1/2)$, where $P$ is the periodic function
of Theorem~\ref{thm:periodic-tilt}. As $p\to\infty$,
\[
 \begin{aligned}
 \log\gamma_p
 &=2\log\big(u_p(1/2)/\sqrt p\big)+o(p)\\
 &=-p\log_2 p+pQ(\log_2 p)+o(p).
 \end{aligned}
\]
The set of limit points of $(\log\gamma_p+p\log_2 p)/p$ is the
nondegenerate interval $[\min Q,\max Q]$.
\end{theorem}

How large is this interval? Its length is $\max P-\min P$.
Theorem~\ref{thm:dyadic-amplitude} bounds it between
$4.6188\cdot10^{-8}$ and $4.6190\cdot10^{-8}$. Even a small
error in the normalized logarithm can mask this variation.
We prove the limit law using Proposition~\ref{prop:strict-dyadic}
alone for nonconstancy.

\begin{proof}
Put $L=p\log_2 p$, $d(x)=\min(x,1-x)$ and, for $0\le r\le1/2$,
\[
 \Phi_p(r)=r\log_2 p-I_*(pr)/p-G(r),\qquad \Phi_p(0)=0 .
\]
This family is bounded and equicontinuous by periodicity and
continuity of $P$, using $rP(\log_2(pr))=O(r)$ at zero. It is
concave since $I_*$ and $G$ are convex. The dyadic identities
$I_*(2y)=2I_*(y)+2y$ and $G(r)-2G(r/2)=-\log(1-r)-r$ give
\[
 \Phi_p(r)=\log(1-r)+2\Phi_p(r/2).
\]
Theorem~\ref{thm:macro-profile} gives
$\log u_p(x)=-Ld(x)+p\Phi_p(d(x))+o(p)$ uniformly.
Write $T_p=-L+2p\Phi_p(1/2)$.
The two bounds on $\log\gamma_p$ meet at $T_p$. For the upper
bound only lags $s\le1/2$ detect the trial phase change. For the
lower bound we use $s\ge1/2-1/p$ and recover all shorter lags by
telescoping. The overlap allows the comparison to lose a power
of $p$ without changing the linear term in the logarithm.

\paragraph{Opposite phases.}
Use $\sigma(x)=\operatorname{sgn}(x-1/2)$ and
$f_\theta=e^{i\theta\sigma}u_p$. Let $A_s$ and $B_s$ denote the
parts of $a_{u_p}(s)$ from same-half and crossing pairs,
respectively. Then
\[
 a_{f_\theta}(s)=A_s+e^{2i\theta}B_s,\qquad
 |a_{u_p}(s)|^2-|a_{f_\theta}(s)|^2=4\sin^2\theta\,A_s B_s .
\]
Only $0<s\le1/2$ contributes to $A_s B_s$. Crossing pairs
have endpoint distances summing to $1-s$, so concavity gives
\[
 B_s\le\exp\big(-L(1-s)+2p\Phi_p((1-s)/2)+o(p)\big).
\]
Same-half distances are $v,v+s$. Their contribution satisfies
$A_s\le\exp(-Ls+p\Phi_p(s)+o(p))$ uniformly. Indeed, after
subtracting the displayed exponent and dividing by $p$, the
excess is at most
\[
 -2v\log_2p+\Phi_p(v)+\Phi_p(v+s)-\Phi_p(s)+o(1).
\]
Its positive part tends uniformly to zero by equicontinuity
when $v\to0$, and the negative term dominates away from zero.
Now
\[
 \begin{aligned}
 \log s+\Phi_p(s)+2\Phi_p((1-s)/2)
 &=\log(s(1-s))+2\Phi_p(s/2)+2\Phi_p((1-s)/2)\\
 &\le -2\log 2+4\Phi_p(1/4)=2\Phi_p(1/2).
 \end{aligned}
\]
The deficit is $4\sin^2\theta\int_0^{1/2}s^p A_sB_s\,ds$.
For fixed $p$, as $\theta\to0$, the squared orbit distance of
$f_\theta$ divided by $\theta^2$ tends to the squared distance of
$\sigma$ from affine functions in $L^2(u_p^2\,dx)$. Indeed the
optimizing phases and slopes tend to zero modulo constant periods
by strict triangle inequality and Fourier decay. They are
$O(|\theta|)$ by linear independence of the tangent vectors, so
linearization gives the asserted distance. By symmetry, writing
expectations with respect to $u_p^2\,dx$, this distance squared is
\[
 1-\frac{(\mathbb E |x-1/2|)^2}{\mathbb E (x-1/2)^2}
 =\frac{\operatorname{Var}(d)}{\mathbb E (x-1/2)^2}
 \ge c/p^2 .
\]
Indeed $p\,d$ has density $v_p^2$, with positive limiting mass
on two separated intervals. Since $S_p\asymp p^{-1}$, the trial
gives $\gamma_p\le Cp^3\exp(T_p+o(p))$ as $p\to\infty$.

\paragraph{Weighted phase comparison.}
For $0\le s<1$ and measurable unimodular $\rho$, define on $[0,1-s]$
\[
 \begin{aligned}
 R_s(x)&=\rho(x+s)\overline{\rho(x)},\qquad
 &w_s(x)&=u_p(x+s)u_p(x),\\
 a_s&=\int w_s, &m_s&=a_s^{-1}\int w_s R_s.
 \end{aligned}
\]
Write $E(s)=\iint |R_s(x)-R_s(y)|^2\,dx\,dy$ on this square.
With $D_p(f)=S_p-J_p(f)$, the variance identity gives
\[
 D_p(u_p\rho)=\int_0^1 s^p a_s\int w_s|R_s-m_s|^2\,dx\,ds.
\]
The inner integral is at least $(\min w_s)E(s)/(2(1-s))$,
since the unweighted mean minimizes the unweighted variance.

We claim that uniformly for $1/2-1/p\le s<1$,
\[
 s^p\,\frac{a_s}{1-s}\min w_s\ge \exp(T_p-o(p)).
\]
Put $r=1-s$. For all $x\in[0,r]$ the
two endpoint distances sum to at most $r$. On the interval
$|x-r/2|\le r/(2p)$ they sum to $r$ and each differs from $r/2$
by at most $1/p$, for large $p$. Integrating there gives
\[
 a_s/(1-s)\ge p^{-1}\exp\big(-Lr+2p\Phi_p(r/2)-o(p)\big).
\]
The chord inequality $\Phi_p(v)\ge2v\Phi_p(1/2)$ and
$T_p<0$ for large $p$ give $\log\min w_s\ge rT_p-o(p)$.
Thus the logarithm on the left of the claim is bounded below by
\[
 p\log(1-r)-Lr+2p\Phi_p(r/2)+rT_p-o(p).
\]
The main term is concave in $r$. It equals zero at $r=0$ and
$T_p$ at $r=1/2$, by the doubling identity for $\Phi_p$. At
$r=1/2+1/p$ it is $T_p+o(p)$ by equicontinuity and $L/p=o(p)$.
This proves the claim on the whole interval.

\paragraph{All lags from long lags.}
To finish the lower bound we show
\begin{equation}\label{eq:long-lag-comparison}
 \int_0^1 E(s)\,ds\le C b^{-5}\int_a^1 E(s)\,ds
 \qquad(0<b\le1/4,\ a=1/2-b).
\end{equation}
Indeed for $h\le b$, the double integral
defining $E(h)$ is controlled by its restriction to $|x-y|\ge a$,
up to a factor $C b^{-2}$.
To see this take two endpoint intervals of length $b/3$ in
$[0,1-h]$. Every point is at distance at least $a$ from every
point in the opposite endpoint interval, with the opposite end
chosen by the midpoint. Join two points through independent
uniform samples in their opposite intervals, using a common sample
if those intervals coincide. All segments then have length at
least $a$, since $(1-h)/2-b/3\ge a$. Bound the squared
difference by three times the sum over segments and average.
Each end segment costs at most $3/b$ times the restricted integral
and the middle segment at most $9/b^2$ times that integral,
by the densities of the samples. Integrate in $h$ and interchange $h$ with
$s=y-x\ge a$ by
$|R_h(x)-R_h(x+s)|=|R_s(x)-R_s(x+h)|$.
This controls $\int_0^b E$ by $C b^{-2}\int_a^1 E$.
Finally $E(s)\le n^2E(s/n)$ by telescoping the products of
$n$ short increments. Each translated pair of variables still lies
in $[0,1-s/n]^2$. Taking $n=\lceil1/b\rceil$ and changing variables
costs at most $n^3$, as claimed.

Take $b=1/p$ for $p\ge4$. The weighted comparison and
\eqref{eq:long-lag-comparison} yield
\[
 D_p(u_p\rho)\ge\exp(T_p-o(p))\int_0^1 E(s)\,ds .
\]
At power one, $u_1=1$ and
$D_1(\rho)=\tfrac12\int_0^1sE(s)\,ds$. Thus
Theorem~\ref{thm:power-all} bounds the squared distance of
$\rho$ to the affine phases by $C\int_0^1 E(s)\,ds$. Passing
to distance weighted by $u_p^2$ costs at most $Cp$.

For an arbitrary unit $f=|f|\rho$, choose phases arbitrarily
on the zero set. Write $\Delta_p=D_p/S_p$. Since
$J_p(f)\le J_p(|f|)$, Theorem~\ref{thm:power-large} gives
$\|f-u_p\rho\|_2^2\le C\Delta_p(f)$. Also $\sqrt{\Delta_p}$ is
uniformly Lipschitz on the unit sphere. Indeed along a unit-speed
great circle of functions, the autocorrelation at any fixed lag
and its first two derivatives along the circle have absolute values
at most $1,2,4$, respectively, by Cauchy--Schwarz. Thus the
second derivative of $J_p$ has absolute value at most $16/(p+1)$.
Since $S_p\asymp p^{-1}$ at infinity, $\Delta_p$ has uniformly
bounded second derivative. Nonnegativity and Taylor's inequality
then bound the squared first derivative by $C\Delta_p$. Integrate
on the circle and use comparability of angular and chordal distance.
This proves $\Delta_p(u_p\rho)\le C\Delta_p(f)$. The triangle
inequality for distance to $\mathcal O_p$ now gives
$\operatorname{dist}_p(f)^2\le\exp(-T_p+o(p))\Delta_p(f)$,
absorbing polynomial factors into the error. Hence
$\log\gamma_p=T_p+o(p)$.
By periodicity, $T_p=-L+pQ(\log_2 p)$. Every phase occurs
along $p=2^{j+\theta}$ as $j\to\infty$. Replacing these powers
by their integer parts leaves the limiting value unchanged. By
Proposition~\ref{prop:strict-dyadic} the continuous $Q$ is
nonconstant, so its range is a nondegenerate interval.
\end{proof}

\section{Dilation and uniqueness for convex weights}\label{sec:power-convex}

The comparison in Section~\ref{power-unique} used homogeneity to
show that two maximizers agree at the ends. For a general convex
weight we can instead vary the interval of lags. The one-sided
derivatives of the optimal value recover the smallest and largest
endpoint values of the optimizers. If the derivatives agree, the
boundary term again vanishes and convexity supplies the correct
sign in the comparison.

\begin{theorem}[Uniqueness under dilation of a convex weight]\label{thm:convex-weights}
Let $R_*>0$ and let $P\in C^2[0,R_*]$ be convex and positive on
$(0,R_*)$. For $0<R<R_*$ put
\[
 Q_R(s)=P(Rs),\qquad
 J_R^P(f)=\int_0^1 Q_R(s)|a_f(s)|^2\,ds,\qquad
 \mathcal S(R)=\sup_{\|f\|_2=1}J_R^P(f).
\]
The set $\mathcal M(R)$ of nonnegative unit maximizers is nonempty.
It is a singleton exactly where the convex function $\mathcal S$
is differentiable. Thus except at countably many radii all complex
unit maximizers form a single orbit under constant phase and modulation.
\end{theorem}
\begin{proof}
Fix $R$ and write $Q=Q_R$. The compactness argument of
Theorem~\ref{thm:power-comparison} applies to every nonnegative
maximizing sequence, using $J_R^P(f)\le\|Q\|_\infty(\int f)^2/2$
for nonnegative unit $f$. In particular $\mathcal M(R)$ is compact
in $L^2$. If $R_j\to R$ and $u_j\in\mathcal M(R_j)$, then $u_j$
is a maximizing sequence at $R$ since the weights converge uniformly.
Positivity, reflection symmetry, the phase description and $C^1$
regularity follow as above, since $Q$ is Lipschitz and positive
at all interior lags. For the regularity estimate first divide
$Q$ and $\mathcal S(R)$ by $\|Q\|_\infty$, so that the coefficient
of $\omega(h)$ in the Euler estimate remains at most one.

Each $J_R^P(f)$ is convex in $R$, hence so is the supremum. Put
\[
 T_R(f)=\int_0^1 sP'(Rs)|a_f(s)|^2\,ds .
\]
The expansion $J_{R+t}^P(f)=J_R^P(f)+tT_R(f)+O(t^2)$ is uniform
on the unit sphere. For $u\in\mathcal M(R)$ and
$u_t\in\mathcal M(R+t)$ the increment of $\mathcal S$ lies between
the increments at $u$ and at $u_t$, in that order. Dividing by $t$
and using the preceding compactness and continuity of $T_R$ gives
\[
 \mathcal S'_-(R)=\min_{u\in\mathcal M(R)} T_R(u),\qquad
 \mathcal S'_+(R)=\max_{u\in\mathcal M(R)} T_R(u).
\]
In particular uniqueness implies differentiability.

Conversely, for $u\in\mathcal M(R)$ set $K_u(s)=Q(s)a_u(s)/2$
on $[0,1]$ and extend evenly. Integration by parts gives
\[
 \int_0^1 sK_u'(s)a_u(s)\,ds
 =\tfrac14\int_0^1 (sQ'(s)-Q(s))a_u(s)^2\,ds
 =\tfrac14\big(RT_R(u)-\mathcal S(R)\big).
\]
Thus the endpoint calculation above yields
\[
 2u(0)^2=2u(1)^2=1+RT_R(u)/\mathcal S(R).
\]
At a differentiability point all maximizers in $\mathcal M(R)$
therefore agree at both endpoints. For any two of them define
$h,c$ as in \eqref{power-difference}. The same comparison with
$Q$ in place of $s^p$ gives
\[
 0\le -\tfrac12\int_0^1 Q''c^2\,ds
       -4\int_0^1 Q(a_h')^2\,ds\le0 .
\]
Indeed $h$ vanishes at both ends and the boundary term
$[Q'c^2]_0^1/2$ vanishes by normalization and support.
As before this forces $h=0$. The disjoint open intervals between
unequal one-sided derivatives each contain a rational, proving
countability.
\end{proof}

\subsection{Excluding exceptional radii by a bound on the weight}

When two maximizers have different endpoints, rescale one to make
the endpoints agree. Their Euler equations then have different
levels. The virial identity controls this difference by the error
in the homogeneity relation $sQ'=\lambda Q$.

\begin{proposition}[A quantitative test for uniqueness]\label{prop:convex-criterion}
At a radius in Theorem~\ref{thm:convex-weights} normalize
$Q(s)=P(Rs)/P(R)$ and suppose $Q(0)=Q'(0)=0$ and
$m=\min_{[0,1]}Q''>0$. Put
\begin{align*}
 s_0&=\int_0^1 Q(s)(1-s)^2\,ds,\qquad
 B=\tfrac12\sup_{0<s\le1}\big(1+sQ'(s)/Q(s)\big),\qquad H=B/s_0,\\
 K&=\tfrac12\|Q''\|_2+\|Q'\|_\infty(\sqrt H+\sqrt B)
       +\tfrac32 H+\sqrt{BH},\\
 \gamma&=\frac{4\|sQ'-\lambda Q\|_2}{1+\lambda-B}.
\end{align*}
If for some $\lambda>B-1$ one has
\[
 \gamma(2K+\gamma H)<m s_0/2,
\]
then $\mathcal M(R)$ is a singleton.
\end{proposition}
\begin{proof}
Write $S=\mathcal S(R)/P(R)\ge s_0$ and $E(f)=\|f'\|_2^2$,
using the ordinary derivative on $[0,1]$. For any $f\in\mathcal M(R)$
let $A=a_f$ and $b=f(0)=f(1)$. The virial formula gives $b^2\le B$.
By symmetry, for $0<s<1$,
\[
 A'(s)=\int_s^1 f'(y)f(y-s)\,dy-bf(s),\qquad
 A''(s)=-a_{f'}(s)-2bf'(s).
\]
These formulas use zero extension of the ordinary derivative in
$a_{f'}$. They show that $A$ is $C^2$ up to the one-sided limits.
Since $Q(0)=Q'(0)=0$, the even kernel
$K_f(s)=Q(|s|)A(|s|)/2$ is $C^2$ on $[-1,1]$, so the Euler
equation gives $f\in C^2[0,1]$.

Differentiating $Sf=K_f*f$ gives
$Sf'-K_f*f'=b(K_f(x)-K_f(1-x))$. Pair with $f'$ and apply
the imaginary variation of Theorem~\ref{thm:power-comparison}
with weight $Q$. Since $b_{f',f}=2(A'+bf)$, this gives
\[
 b\int_0^1 QA f'=\langle f',Sf'-K_f*f'\rangle
 \ge 2\int_0^1 Q(A'+bf)^2 .
\]
Using $A''$ above and integrating by parts, with $A(1)=0$, yields
\begin{align*}
 S E(f)&=-\int_0^1 QA A''-b\int_0^1 QA f'\\
 &\le \int_0^1 Q\big((A')^2-2(A'+bf)^2\big)
 \le 2b^2\int_0^1 Q f^2\le b^2 .
\end{align*}
Here the discarded curvature term is $-\int Q''A^2/2$ and the
last step uses $Q(s)\le s$ and reflection symmetry. Thus $E(f)\le H$.

Suppose there are distinct maximizers $u,v$. By the equal endpoint
comparison we may order them so that $b=u(0)<v(0)$. Put
$d=b^2/v(0)^2$, $z=\sqrt d\,v$ and
\[
 w=(u+z)/2,\quad h=(u-z)/2,\quad
 a=(a_u+a_z)/2,\quad c=(a_u-a_z)/2.
\]
The two Euler levels are $S$ and $dS$. Write $\Delta=S(1-d)$,
$M=S(1+d)/2$ and $r=\|c\|_2>0$ since $c(0)=(1-d)/2$.
Subtract the virial identities for $u,v$, multiplying the latter
by $d^2$, and use $a_z=d a_v$. This gives
\[
 4\int_0^1 (sQ'-\lambda Q)ac
 =\Delta\big(2b^2-(1+d)(1+\lambda)\big).
\]
As $b^2\le dB$ and $\|a\|_\infty\le1$, we obtain $\Delta\le\gamma r$.

Let $\bar K=(K_u+K_z)/2$ and $L=(K_u-K_z)/2$. The difference
equation $Mh-\bar K*h=L*w-\Delta w/2$ has $h(0)=h(1)=0$.
Repeat \eqref{power-difference}, using $D_z=dD_v$ at level $dS$.
The term $[Q'c^2]_0^1/2$ still vanishes because $Q'(0)=0$.
Differentiating the extra term $-\Delta w/2$ and pairing with
$2h'$ therefore gives
\[
 \tfrac m2 r^2\le \tfrac12\int_0^1 Q''c^2+4\int_0^1 Q(a_h')^2
 \le -\Delta\langle h',w'\rangle
 =\Delta\langle h,w''\rangle .
\]
Differentiate the average equation
$Mw+\Delta h/2=\bar K*w+L*h$ twice and pair with $h$. Grouping
opposite lags gives
\[
 M\langle h,w''\rangle
 =\Delta E(h)/2+\tfrac12\int_0^1(Qa)''c+\int_0^1 Qc\,a_h'' .
\]
In the last term both integrations by parts are justified by
$Q(0)=Q'(0)=0$ and $a_h(1)=a_h'(1)=0$.
We have $E(h)\le H$, $\|a_h''\|_\infty\le H$ since $h(0)=0$,
and from the formulas for $A',A''$,
\[
 \|a'\|_2\le\sqrt H+\sqrt B,\qquad
 \|a''\|_2\le H+2\sqrt{BH}.
\]
Hence $M\langle h,w''\rangle\le\Delta H/2+Kr$.
Using $M\ge s_0/2$ and $\Delta\le\gamma r$ now gives
$m s_0/2\le\gamma(2K+\gamma H)$, a contradiction.
\end{proof}

For example, $P(t)=t^2(1+\varepsilon t)$ has no exceptional radii
when $|\varepsilon|R_*\le10^{-4}$. Indeed with $\alpha=\varepsilon R$
we have $Q=s^2(1+\alpha s)/(1+\alpha)$ and
$sQ'-2Q=\alpha s^3/(1+\alpha)$. Thus $m>19/10$,
$\|Q'\|_\infty,\|Q''\|_\infty<21/10$, $s_0>1/31$ and $B<8/5$.
These give $H<50$, $K<105$ and, at $\lambda=2$,
$\gamma<20/(7\cdot9999\sqrt7)<1/8000$. In particular
$\gamma(2K+\gamma H)<19/620<m s_0/2$.

\section{Computing the sharp constant from the constant function}
\label{sec:intrinsic}

There are two ways to start the normalized iteration at $1$.
Varying the exponent from $1$ to $2$ gives a convergence proof
using only the local linearization along the maximizing branch.
At the quadratic power, three iterations with the exponent fixed
already suffice to reach a region of contraction. We give explicit
error bounds for this second method and then control the growth of
the polynomial degrees by projection.

\subsection{Continuation in the power}

\begin{theorem}[Polynomial iteration with varying power]\label{thm:power-deform}
For each integer $N\ge1$ put $g_0=1$ and
$g_j=G_{P_{N,j}}(g_{j-1})$ for $1\le j\le 2N$, where
\[
 P_{N,j}(s)=
 \begin{cases}
 s\displaystyle\sum_{d=0}^{N}(-1)^d\binom{j/N}{d}(1-s)^d,
       &1\le j\le N,\\
 s^2,&N<j\le 2N .
 \end{cases}
\]
All the $g_j$ are strictly positive polynomials with rational
coefficients. There are constants $C<\infty$ and $0<\sigma<1$
independent of $N$ such that
\[
 0\le \frac{\|g_{2N}\|_2^4}{4J(g_{2N})}-C_1
      \le C N^{-2}\sigma^{2N}.
\]
\end{theorem}
\begin{proof}
Work on the real reflection-symmetric subspace.
Theorem~\ref{thm:power-all} gives an analytic curve $p\mapsto u_p$.
The derivative $D\Phi_p(f)$ depends continuously on $(p,f)$
wherever $G_p(f)\ne0$, since the cubic map $G_P$ depends linearly
and continuously on the weight in uniform norm.
Lemma~\ref{lem:power-linearization} gives
$\|D\Phi_p(u_p)\|<1$. By compactness of the graph over $[1,2]$
there are $r>0$ and $0<\sigma<1$
such that $\Phi_p$ is $\sigma$-Lipschitz on the ball of radius
$r$ about $u_p$ for every $p\in[1,2]$. We can also require a
uniform positive lower bound for $\|G_p(f)\|_2$ on these balls.
Changing the weight there by a sufficiently small amount in
uniform norm changes the normalized output by at most a constant
times that amount.

For $0<\alpha\le1$ the coefficients after the constant in
$(1-x)^\alpha$ are nonpositive and their absolute values sum
to one by monotone convergence as $x\uparrow1$. Consequently
\[
 0\le P_{N,j}(s)-s^{1+j/N}
     \le s(1-s)^{N+1}\le1/(N+2)\qquad(1\le j\le N).
\]
Positivity at interior lags gives strict positivity of every
iterate. Integrating the autocorrelation up to $1-s$ and splitting
the kernel integral at $y=x$ preserve rational polynomial coefficients.
By homogeneity $f_j=g_j/\|g_j\|_2$ follows the normalized iteration.
Put $p_j=1+\min(j/N,1)$ and $e_j=\|f_j-u_{p_j}\|_2$. We have
$e_0=0$ and $\|u_{p_j}-u_{p_{j-1}}\|_2\le C'/N$ by analyticity.
For $j\le N$ the preceding estimates give
$e_j\le\sigma e_{j-1}+C''/N$ whenever $e_{j-1}+C'/N\le r$.
For large $N$ induction gives $e_j\le C''/((1-\sigma)N)$
throughout the first pass. The last $N$ steps give
$e_{2N}\le\sigma^N e_N$. Stationarity on the sphere implies
$S-J(f_{2N})=O(e_{2N}^2)$. Taking reciprocals and enlarging
$C$ for the remaining finitely many $N$ proves the assertion.
\end{proof}

\subsection{Three steps at the quadratic power}

Write $G=G_2$, $\Phi=\Phi_2$ and let $\angle$ denote spherical
distance on the real unit sphere. For a real unit input $f$ put
\[
 R(f)=\frac{\|G(f)-J(f)f\|_2^2}{J(f)^2}.
\]
For $f>0$ there is a probability interpretation. Multiply the
reference law $\rho$ of Proposition~\ref{prop:entropy-minimum} below
by the product of the four values of $f$ divided by $30J(f)$.
Differentiating its normalizing integral in directions $fg$
for bounded $g$ shows that its common marginal density is
$m_f=fG(f)/J(f)$. Thus $R(f)=\int_0^1(m_f-f^2)^2/f^2$.
The norm formula also applies to signed inputs.

Put $q=x(1-x)$, $h=10+7q-95q^2$ and $z=h/\|h\|_2$.
Let $\mathcal C$ be the closed cap of angular radius $.004$ about
$z$ on the real reflection-symmetric unit sphere.

\begin{theorem}[Convergence from the constant function]\label{thm:constant-start}
The map $\Phi$ takes $\mathcal C$ into itself with angular
Lipschitz constant $1/2$. Its fixed point there is $u_2$.
For every $f\in\mathcal C$,
\[
 \angle(f,u_2)\le2\arctan\sqrt{R(f)},\qquad
 0\le\frac1{4J(f)}-C_1\le300R(f).
\]
The sequence $f_n=\Phi^n(1)$ belongs to $\mathcal C$ for $n\ge3$,
and for these $n$,
\[
 0\le\frac1{4J(f_n)}-C_1\le .005\cdot4^{3-n}.
\]
\end{theorem}

The proof has two steps. The quartic trial $h$ lets us test
entry into the cap and bound the derivative of the iteration
there by polynomial integration. Contraction then gives a fixed
point, but does not yet identify its level. We use the Euler
equation to bound its derivative norm and apply
Proposition~\ref{prop:power-slope} to identify it as the global
maximizer. Throughout this subsection unmarked integrals are
over $[0,1]$.

\begin{lemma}\label{lem:trial-polynomial}
Write $j=J(z)$, $a=a_z$ and $A_z=DG(z)$ on the real symmetric
subspace. Then $\angle(\Phi^3(1),z)<.003$ and
\begin{align*}
 .0354&<j<.0355,& \|G(z)-jz\|_2&<.000064,\\
 \|A_z-3jz\otimes z\|_{\mathrm{HS}}^2&<.00017,&
 \int s^2z^2&<.361,\\
 \int a^2&>.289,& \int s^2 z&>.3408,\qquad \int s a<.1731 .
\end{align*}
\end{lemma}
\begin{proof}
Here are finite sums for the arithmetic. Write $I(p)=\sum_i
[x^i]p/(i+1)$ for polynomial integration and $H=I(h^2)=41869/630$.
Use the Volterra convolution
$(p\star g)(x)=\int_0^x p(s)g(x-s)\,ds$ and its monomial rule
$x^i\star x^j=i!j!x^{i+j+1}/(i+j+1)!$. For symmetric $p$,
\[
 a_p(s)=(p\star p)(1-s),\quad F_p=(s^2a_p)\star p,\quad
 G(p)(x)=(F_p(x)+F_p(1-x))/2.
\]
The first identity uses reflection in the second factor.
Substituting $h$ gives the following rational comparisons, with
the integration variable denoted by $s$ or $x$ as appropriate:
\begin{align*}
 .035407&<I(hG(h))/H^2=j<.035408,\\
 4\cdot10^{-9}&<I(G(h)^2)/H^3-j^2<4.09\cdot10^{-9},\\
 I(s^2 h^2)&<.361H,\qquad I(a_h^2)>.289H^2,\qquad
 I(s a_h)<.1731H,\\
 I(s^2h)^2&>(.3408)^2 H .
\end{align*}
These imply the stated scalar bounds since $h>0$ and $a=a_h/H$.
For the entry estimate put $p_1=1-6q^2$, $p_2=G(p_1)$ and
$p_3=G(p_2)$. By the same rule,
\[
 8\cdot10^{-6}<
 \frac{H I(p_3^2)}{I(p_3 h)^2}-1<9\cdot10^{-6}.
\]
Since $24G(1)=p_1$ and $p_3,h$ are positive, the middle quantity
is the squared tangent of the required angle.

For the operator bound identify a symmetric function with its
restriction to $[0,1/2]$ with measure $2\,dx$. Put $d=|x-y|$,
$l=1-x-y$. The kernel from differentiating the final factor of
$G(z)$ is $(d^2a(d)+l^2a(l))/4$. For a symmetric direction $k$
the two terms of the correlation differential coincide by reflection.
Half this differential multiplied by $s$ is therefore $T_z k$,
where $T_z$ maps into $L^2([0,1],ds)$ with kernel
$s(z(x+s)+z(1-x+s))/2$, using zero extension.
The remaining term of $A_z$ is $2T_z^*T_z$ by the quadratic form
of the derivative. Thus on $0\le x\le y\le1/2$, the kernel of
$4H(A_z-3jz\otimes z)$ is
\begin{align*}
 D(x,y)={}&d^2a_h(d)+l^2a_h(l)-12j h(x)h(y)\\
 &+2\sum_{(u,v,b)}\int_0^b s^2 h(u+s)h(v+s)\,ds ,
\end{align*}
with triples $(x,y,1-y),(x,1-y,y),(1-x,y,x),(1-x,1-y,x)$.
In each integral replace $s^i$ by $b^{i+1}/(i+1)$ after expansion.
Squaring and integrating over the triangle gives
\[
 .000167<
 \frac1{2H^2}\sum_{i+k\le22}
 \frac{[x^iy^k]D^2}{2^{i+k+2}(i+1)(i+k+2)}
 <.000168 .
\]
The middle term is the squared Hilbert--Schmidt norm in the
statement, since the two triangles and the two measure factors
give the multiplier $8/(4H)^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:constant-start}]
The symmetric four-linear form of $J$ is bounded on real unit
inputs by $S\le1/12$. Indeed the mixed correlation
$(a_{f+g}-a_{f-g})/4$ has norm at most $\sqrt S$ in
$L^2(s^2\,ds)$ for unit $f,g$ by the parallelogram identity.
Pair two such correlations and average over the three pairings.
Hence for $f\in\mathcal C$ and $r=.004$,
\[
 J(f)\ge j-4Sr>.034,\qquad \|DG(f)-A_z\|\le6Sr .
\]
For a unit tangent $k$ at $f$, $|\langle k,z\rangle|\le r$.
Lemma~\ref{lem:trial-polynomial} gives
$\|DG(f)k\|_2\le .014+6Sr+3jr<.017$.
Differentiation of normalization projects orthogonally and divides
by $\|G(f)\|_2\ge J(f)$. The shorter great-circle arc between two
points of the cap stays in the cap, since its sine interpolation
coefficients are nonnegative and sum to at least one.
Integrating along this arc gives angular contraction by $1/2$.
As $G(z)-jz$ is orthogonal to $z$,
$\angle(z,\Phi(z))\le .000064/j<.00181$, proving invariance.
The cap is complete and the fixed point $v$ is nonnegative by
iteration from $z>0$. It satisfies $G(v)=J(v)v$, so the support
and regularity arguments for the Euler equation give a positive
Euler state.

\paragraph{Identifying the fixed point.}
We verify the hypothesis of Proposition~\ref{prop:power-slope}
without assuming $J(v)=S$. Write $A=a_v$, $b=v(0)=v(1)=\sqrt{3/2}$
and $\mu=J(v)$. The derivative calculation in
Proposition~\ref{prop:convex-criterion} uses just the Euler
equation and $D_v(iv')\ge0$, available at level $\mu$ by
Proposition~\ref{prop:power-order}. Taking $Q(s)=s^2$, keeping
the curvature term $-\int A^2$ and completing the square gives
\begin{align*}
 \mu E(v)&\le\int s^2\big((A')^2-2(A'+bv)^2\big)-\int A^2\\
 &= 3\int s^2v^2-\int A^2-\int s^2(A'+2bv)^2\\
 &\le 3\int s^2v^2-\int A^2
          -12\left(b\int s^2v-\int s A\right)^2 .
\end{align*}
The last line uses Cauchy--Schwarz with weight $s^2$ and $A(1)=0$.
By symmetry and unit normalization, $s^2$ in
$\int s^2(v^2-z^2)$ can be replaced by
$(s^2+(1-s)^2)/2-3/8$, of modulus at most $1/8$.
Also $\|A-a\|_\infty\le2r$ and $\int(A+a)\le1$.
Lemma~\ref{lem:trial-polynomial} therefore yields
\[
 \int s^2v^2<.362,\qquad \int A^2>.281,\qquad
 \int s^2v>.3408-r/\sqrt5>.339,\qquad \int s A<.1771 .
\]
It follows that
$\mu E(v)<3(.362)-.281-12(1.224\cdot.339-.1771)^2<.13$.
Since $\mu>.034$, we have $E(v)<4$ and the slope criterion
identifies $v=u_2$.

\paragraph{Error estimates.}
For $e=\|f-v\|_2\le.008$ the four-linear bound and
$\langle v,f-v\rangle=-e^2/2$ give
$S-J(f)\le S(8+4e+e^2)e^2$. The error in the reciprocal
$1/(4J(f))$ is therefore at most $70e^2$.
Contraction gives
\[
 e\le\angle(f,v)\le2\angle(f,\Phi(f))=2\arctan\sqrt{R(f)} .
\]
For $f_n$ we also have $e\le .008\cdot2^{3-n}$ by the entry
estimate of Lemma~\ref{lem:trial-polynomial}. This proves both bounds.
\end{proof}

\subsection{Controlling the polynomial degrees}

An unprojected step can take a polynomial of degree $d$ to one
of degree $3d+4$. The following regularity estimate permits
projection after every step.

\begin{lemma}[Entire extension of the quadratic profile]\label{lem:intrinsic-entire}
The restriction of $u_2$ to $[0,1]$ extends to an entire function.
In particular, for orthogonal projection $\Pi_d$ in $L^2[0,1]$
onto polynomials of degree at most $d$,
$\|(I-\Pi_d)u_2\|_2=O(2^{-d})$.
\end{lemma}
\begin{proof}
Set $u=u_2$, $a=(u\star u)(1-\cdot)$, $P(s)=s^2a(s)$ and
$F=P\star u$. We have $2Su(x)=F(x)+F(1-x)$ and $u$ is smooth
by Lemma~\ref{lem:power-regularity}.
Write $W_j=\|u^{(j)}\|_\infty$, $B_j=\sqrt{j!}$
and $D=2/(1-2^{-1/2})$. Then
$\sum_{j=0}^n B_jB_{n-j}\le D B_n$ since
$\binom nj\ge2^{\min(j,n-j)}$.

Fix $A\ge\max(1,W_0,W_1)$. We prove $W_j\le AT^j B_j$ for
some fixed $T\ge1$. Suppose the bounds hold through $n-1$, $n\ge2$.
For $1\le l\le n-1$,
\[
 (u\star u)^{(l)}
 =u(0)u^{(l-1)}+u'\star u^{(l-1)}
     +\sum_{j=0}^{l-2}u^{(l-1-j)}u^{(j)}(0).
\]
Hence $\|a^{(l)}\|_\infty\le(2+D)A^2 T^{l-1}B_{l-1}$.
The product rule gives $\|P^{(l)}\|_\infty\le C A^2 T^l B_{l+1}$
for an absolute $C$, since $l(l-1)B_{l-3}/B_{l+1}\le\sqrt{3/2}$
for $l\ge3$ and $\|a\|_\infty\le1$ handles the low orders.
Since $P(0)=0$,
\[
 F^{(n)}=P'\star u^{(n-1)}
      +\sum_{j=0}^{n-2}P^{(n-1-j)}u^{(j)}(0).
\]
Consequently $S W_n\le(\|P'\|_\infty A+CDA^3)T^{n-1}B_n$,
closing the induction for sufficiently large fixed $T$.
Taylor's remainder on $[0,1]$ tends to zero and the series about
$1/2$ has infinite radius. Taking the maximum on the circle
of radius one about $1/2$ gives the asserted projection bound
by comparison with the Taylor polynomial.
\end{proof}

\begin{corollary}[Polynomial bit complexity]\label{cor:single-polynomial-bits}
For each integer $B\ge1$ a deterministic algorithm returns a
rational interval of length $2^{-B}$ containing $C_1$ in a
number of bit operations polynomial in $B$. It starts at the
quartic $h$, uses $O(B)$ iterations and stores a single polynomial
of degree $O(B)$ for each iterate.
\end{corollary}
\begin{proof}
For $d=16,32,64,\ldots$ start at $z$ and perform $d$ steps.
At each step project $\Phi(f)$ by $\Pi_d$, round the monomial
coefficients to nearest multiples of $2^{-2d}$, average with the
reflection and normalize to get the next $f$. Resolve ties toward
zero. Stop as soon as $300R(f)\le2^{-B}$ and use $1/(4J(f))$
as the upper endpoint. All the tests are rational on a polynomial
$p$ before normalization, since for $f=p/\|p\|_2$,
\[
 \frac1{4J(f)}=\frac{\|p\|_2^4}{4J(p)},\qquad
 R(f)=\frac{\|p\|_2^2\|G(p)\|_2^2}{J(p)^2}-1 .
\]

Write $y$ for a step before final normalization. Rounding costs
at most $(d+1)2^{-2d}\le2^{-d}$ in norm.
Since $\Pi_d z=z$, $\|y-z\|_2\le .00181+.002+2^{-d}$ for inputs
in the cap by the proof of Theorem~\ref{thm:constant-start}.
For a unit $w$ with $\|y-w\|_2<1$, the angle to $w$ is at most
$\arcsin\|y-w\|_2$ by projection onto the line of $y$.
Thus each new input stays in the cap. With $v=u_2$ this gives
\[
 \angle(y/\|y\|_2,v)
 \le 1.01\left(\tfrac12\angle(f,v)+\|(I-\Pi_d)v\|_2+2^{-d}\right),
\]
using $\|y-v\|_2<.008$. By Lemma~\ref{lem:intrinsic-entire},
after $d$ steps the angle to $v$ is $O(.505^d)$ and the angle to
$\Phi(f)$ is at most $3/2$ times that distance. Thus
$R(f)=O(.505^{2d})$ and the test succeeds by $d=O(B)$.
Summing the doubled degrees gives the stated iteration count.

For the bit bound, compute $\Pi_d G(p)/\|G(p)\|_2$ with the
unprojected norm in the denominator. Its square is rational, so
comparisons with dyadic midpoints use signs and squaring.
The Gram matrix for projection has entries
$1/(i+j+1)$ for $0\le i,j\le d$. Clearing denominators by
$(2d+1)!$ and bounding minors by determinant expansion gives
polynomial bit length for the inverse computed by rational
elimination. The right sides for the normalized input are bounded
by one by Cauchy--Schwarz. Thus rounded coefficients have polynomial
bit length independently at each step, including after reflection
by the binomial formula. Starting with these dyadic coefficients,
the fixed number of polynomial products, substitutions and
integrations in one step take polynomially many operations on
numbers of polynomial bit length. In particular the integer divisors
from integration divide a factorial of index $O(d)$. This also
bounds the cost of the rounding comparisons by binary search and
of the final rational evaluation.
\end{proof}
\section{Attainment of the sharp stability constants}\label{sec:global-stability}

We return to the quadratic weight. Let $w=u_2$, $S=S_2$,
$J=J_2$ and $\mathcal O=\{e^{i(\theta+\tau x)}w:\theta,\tau\in\R\}$.
For $f\in L^2[0,1]$ put
\[
 M(f)=\sup_{\tau\in\R}|\langle f,e^{i\tau x}w\rangle|.
\]
For nonzero $f$ this is a positive maximum by Fourier uniqueness
and decay, since $w>0$. For unit $f$ the squared distances to
$\mathcal O$ and to the cone $\R_+\mathcal O$ are respectively
\[
 d_1(f)^2=2(1-M(f)),\qquad d_2(f)^2=1-M(f)^2 .
\]
Define
\[
 c_j=\inf_{\|f\|_2=1,\ f\notin\mathcal O}
            \frac{S-J(f)}{d_j(f)^2},\qquad j=1,2 .
\]
Both constants are positive by Theorem~\ref{thm:power-all}.
Since $d_2/d_1\to1$ as $d_1\to0$, the local threshold
$c_{\rm loc}=\liminf_{d_1(f)\to0,\ d_1(f)>0}(S-J(f))/d_j(f)^2$
is independent of $j$.

Two thresholds govern compactness. One comes from approaching
the orbit. The other arises when $M(f)$ tends to zero. For example,
$f_\epsilon=\epsilon^{-1/2}\mathbf1_{[0,\epsilon]}$ gives
$J(f_\epsilon)=\epsilon^3/30$ and $M(f_\epsilon)=O(\sqrt\epsilon)$.
Its two quotients tend to $S/2$ and $S$. We will separate both
of these limits and the local one from the global infima.

\begin{theorem}[Attainment away from the optimizing orbit]\label{thm:orbit-attainment}
For the complex unit sphere,
\[
 0<c_1<0.0144935<S/2,\qquad
 0<c_2<0.015645<S,\qquad
 0.0414<c_{\rm loc}<0.044 .
\]
For each quotient every minimizing sequence has a subsequence
converging strongly modulo modulation to a minimizer outside
$\mathcal O$. All minimizers have smooth representatives on $[0,1]$.
\end{theorem}

The proof first approximates $w$ by a polynomial and separates
the largest transverse eigenvalue of the linearization. This gives
the local threshold. An odd polynomial of degree seven gives upper bounds
for both global quotients below the local and vanishing-overlap
thresholds. After alignment, the first strict comparison excludes
convergence to the orbit, and the second prevents loss of mass
in a weak limit. A variational argument at the finitely many
maximizing frequencies gives smoothness.

\subsection{Polynomial estimates for the profile}

\begin{lemma}\label{lem:stability-profile}
Let $P_j$ be the Legendre polynomial with $P_j(1)=1$ and put
\[
 \begin{aligned}
 H(x)&=\sum_{j=0}^6 b_jP_{2j}(2x-1),\qquad u=H/\|H\|_2,\\
 (b_0,\ldots,b_6)&=(10000000,4223382,-1707359,-59962,28168,-634,-115).
 \end{aligned}
\]
Then
\[
 \|w-u\|_2<2\cdot10^{-7},\qquad
 0.0354<S<0.03541,\qquad 32\int_0^{1/32}w^2<1.54 .
\]
\end{lemma}
\begin{proof}
Use the quartic $h=10+7x(1-x)-95x^2(1-x)^2$ of
Theorem~\ref{thm:constant-start}. Put $N=\int_0^1 H^2$,
$j=J(u)$ and $G=G_2$. The rational tests are
\[
 \begin{aligned}
 0&<\langle H,h\rangle,\qquad
 N\|h\|_2^2<(1+0.0022^2)\langle H,h\rangle^2,\\
 0.035407&<j<0.035408,\qquad 32\int_0^{1/32}H^2<1.53N,\\
 0&<\frac{\|G(H)\|_2^2}{N^3}-j^2<(3.3\cdot10^{-9})^2 .
 \end{aligned}
\]
For explicit evaluation the coefficient of $x^k$ in
$P_n(2x-1)$ is $(-1)^{n-k}\binom nk\binom{n+k}k$ for
$0\le k\le n$. Integrate monomials by
$\int_0^b x^k\,dx=b^{k+1}/(k+1)$. For the row $G(H)$ use
$x^i*x^k=i!k!x^{i+k+1}/(i+k+1)!$ for convolution from zero
to $x$. Thus $a_H(s)=(H*H)(1-s)$,
$F=(s^2a_H)*H$, $G(H)(x)=(F(x)+F(1-x))/2$ and
$j=\int_0^1 H G(H)/N^2$.

The first line puts $u$ inside the contraction cap. The last line
bounds $\|G(u)-ju\|_2^2$, hence by contraction
\[
 \|w-u\|_2\le2\arctan\big(\|G(u)-ju\|_2/j\big)<2\cdot10^{-7}.
\]
The remaining claims follow from $|J(w)-J(u)|\le4\|w-u\|_2$
and $\|w^2-u^2\|_1\le2\|w-u\|_2$.
\end{proof}

\subsection{The weakest transverse direction}

\begin{proposition}[The local stability constant]\label{prop:local-separation}
The least quadratic deficit on unit vectors real-orthogonal to
$w,iw,i(x-1/2)w$ equals $c_{\rm loc}$. Its eigenspace is
one-dimensional over the reals and lies in the imaginary odd
sector. Moreover $0.0414<c_{\rm loc}<0.044$.
\end{proposition}
\begin{proof}
Take the tangent space in the real Hilbert structure and write
$c_h$ for the differential of the autocorrelation at $w$ in
direction $h$. For $\Re\langle h,w\rangle=0$ the quadratic
deficit of $(w+h)/\|w+h\|_2$ is
\[
 D(h)=2S\|h\|_2^2-2\Re\int_0^1 s^2a_w(s)\overline{a_h(s)}\,ds
                 -\int_0^1 s^2|c_h(s)|^2\,ds .
\]
This follows by expanding $a_{w+h}=a_w+c_h+a_h$ and using
stationarity. The remainder is $O(\|h\|_2^3)$ uniformly by
Cauchy--Schwarz.

\paragraph{Folding the four sectors.}
Split by conjugation and reflection about $1/2$. Represent each
real coefficient function on $[0,1/2]$ with measure $2\,dx$.
For a real symmetric $g$ and $r=|x-y|$, $l=1-x-y$, use
\[
 \begin{aligned}
 B_{\pm,g}(x,y)&=\tfrac14\big(r^2a_g(r)\pm l^2a_g(l)\big),\\
 T_{\pm,g}(s,x)&=\tfrac{s}{2}\big(g(x+s)\pm g(1-x+s)\big),\\
 A_{\pm,g}&=B_{\pm,g}+2T_{\pm,g}^*T_{\pm,g}.
 \end{aligned}
\]
Here $T_{\pm,g}$ maps to $L^2([0,1],ds)$ using zero extension.
Suppress the index $g$ at $w$. In the order real even, real odd,
imaginary even, imaginary odd the compact operator $C$ in
$D(h)=2S\|h\|_2^2-2\Re\langle Ch,h\rangle$ has blocks
\[
                          A_+,\quad B_-,\quad B_+,\quad A_- .
\]
Indeed the convolution in the middle term folds to $B_\pm$.
For real odd and imaginary even inputs $c_h=0$ by reflection.
For real even $h$ one has $s c_h=2T_+h$ and for imaginary odd
$h=ik$ one has $s c_h=-2iT_-k$. The modulation symmetry gives
$A_-m=Sm$ for $m(x)=(2x-1)w(x)$, since $S I-A_-$ is nonnegative
and its form vanishes at $m$.

\paragraph{Isolating the leading eigenvalue.}
For the polynomial $u$ of Lemma~\ref{lem:stability-profile} set
$t=2x-1$, $p=-217t+530t^3-252t^5$, $m_u=tu$ and
$R(K,z)=\langle Kz,z\rangle/\|z\|_2^2$. Direct integration gives
\[
 \begin{aligned}
 \|A_{+,u}-3J(u)u\otimes u\|_{\rm HS}^2&<0.000169,&
 \|B_{-,u}\|_{\rm HS}^2&<0.000657,\\
 \|A_{-,u}\|_{\rm HS}^2&<0.001467,& R(B_{-,u},t)&<-0.0239,\\
 R(A_{-,u},p)&>0.01358,& \|m_u\|_2^2&>0.44,\\
 |\langle m_u,p\rangle|^2&<0.00002\|m_u\|_2^2\|p\|_2^2 .
 \end{aligned}
\]
To verify these inequalities set $N=\int_0^1 H^2$. On
$0\le x\le y\le1/2$ take $r=y-x$ and $\sigma\in\{1,-1\}$.
The kernel $4N A_{\sigma,u}$ is
\[
 r^2a_H(r)+\sigma l^2a_H(l)
 +2\sum_{(a,b,d,\nu)}\nu\int_0^d s^2H(a+s)H(b+s)\,ds ,
\]
where the four tuples are $(x,y,1-y,1)$, $(x,1-y,y,\sigma)$,
$(1-x,y,x,\sigma)$ and $(1-x,1-y,x,1)$.
For $4N B_{\sigma,u}$ omit the sum. For the even residual
subtract $12J(u)H(x)H(y)$ before dividing by $4N$.
For any resulting kernel $K$, integrate $8K^2$ or
$8K(x,y)z(x)z(y)$ on the triangle to get the squared norm or
the Rayleigh numerator. The moment of $x^iy^j$ on the triangle
is $2^{-(i+j+2)}/((i+1)(i+j+2))$. These rules and the
one-variable rules of Lemma~\ref{lem:stability-profile} give
the displayed bounds by rational operations.

Cauchy--Schwarz gives $\|T_{\pm,g}\|_{\rm HS}\le\|g\|_2$ and
$\|B_{\pm,w}-B_{\pm,u}\|_{\rm HS}\le2\|w-u\|_2$, whence
$\|A_{\pm,w}-A_{\pm,u}\|_{\rm HS}<1.2\cdot10^{-6}$.
On $w^\perp$ in the even space $B_+\le A_+$ and
$R(A_+,z)<0.0131$, using
$|\langle u,z\rangle|\le\|u-w\|_2\|z\|_2$.
The test for $B_-$ forces a negative eigenvalue below $-0.0238$,
so every positive eigenvalue is less than
$\sqrt{0.000658-0.0238^2}<0.01$.

On $m^\perp$ the squared Hilbert--Schmidt norm of $A_-$ is
less than $0.001468-0.0354^2<0.0147^2$.
The squared normalized overlap of $p$ with $m$ is below $0.00003$
since $\|m-m_u\|_2\le\|w-u\|_2$. Projecting $p$ off $m$ therefore
gives a Rayleigh quotient above
$0.01357-0.0355\cdot0.00003>0.0135$.
Thus the largest transverse eigenvalue $\lambda$ of $C$ belongs
to the odd imaginary block and is simple since
$2(0.0135)^2>0.0147^2$.

\paragraph{Passing to the quotient.}
Rotate and modulate a nearest point to $w$. The aligned unit
function has the form $f=M(f)w+h$ with $h$ real-orthogonal to
$w,iw,i(x-1/2)w$ by stationarity of the distance. Then
$\|h\|_2^2=d_2(f)^2=(1+M(f))d_1(f)^2/2$ and the expansion above
gives $S-J(f)=D(h)+O(\|h\|_2^3)$.
Conversely a normalized perturbation along a unit transverse
eigenvector has distance $|\epsilon|+o(|\epsilon|)$ to the orbit.
Indeed the nearest parameters tend to zero modulo the constant
phase period by Fourier decay and
$|\int_0^1 w^2 e^{i\tau x}\,dx|<1$ for $\tau\ne0$.
They are $O(|\epsilon|)$ by linear independence of the two orbit
derivatives. Their first-order displacement is orthogonal to the
perturbation, and zero parameters give the matching upper bound.
Hence $c_{\rm loc}=2(S-\lambda)$, giving the asserted interval.
\end{proof}

\subsection{The competitor and compactness}

\begin{proof}[Proof of Theorem~\ref{thm:orbit-attainment}]
Use the Legendre polynomials of Lemma~\ref{lem:stability-profile}.
Our competitor is odd about $1/2$. Set
\[
 P(t)=t-0.218P_3(t)-0.085P_5(t)+0.013P_7(t),\qquad
 D=\int_0^1P^2,\qquad f(x)=P(2x-1)/\sqrt D .
\]
Then $\|f\|_2=1$. For the unit polynomial $u$ in that lemma let
$V(t)=u((1+t)/2)$ and $\epsilon=2\cdot10^{-7}$. By stationarity
and $\|u-w\|_2<\epsilon$,
\[
 S-J(u)\le(8+4\epsilon+\epsilon^2)\epsilon^2 .
\]
Indeed the linear term in $u-w$ is
$4S\Re\langle w,u-w\rangle=-2S\|u-w\|_2^2$. Each four-linear
term is bounded in modulus by the product of the four norms by
Cauchy--Schwarz. This gives the estimate since $S<1$.
For either real polynomial $Q=P,V$, the numerator of the normalized
energy is
\[
 \int_0^1 s^2\left(\int_0^{1-s}
          Q(2x-1)Q(2x+2s-1)\,dx\right)^2 ds ,
\]
with denominator $(\int_0^1Q^2)^2$. Polynomial integration gives
$J(f)>0.031141206$ and $J(u)<0.0354074302$, hence $S<0.035407431$.

\paragraph{The overlap.}
By symmetry and Cauchy--Schwarz, $M(f)$ differs by at most
$\epsilon$ from $\sup_{T\ge0}|L(T)|$, where
\[
 L(T)=D^{-1/2}\int_0^1P(t)V(t)\sin(Tt)\,dt .
\]
The polynomials $P(t)/t$ and $V$ are positive on $[0,1]$ by
Sturm's rule. Thus $L$ is nonnegative and concave on $[0,\pi]$.
At $T_0=2.09567$ the alternating Taylor bounds give
\[
 L(T_0)<0.85281985,\qquad 0<L'(T_0)<0.00000124 .
\]
For the upper bounds replace $\sin(T_0t)$ and $\cos(T_0t)$ by
their Taylor polynomials of degrees $17$ and $16$ respectively.
For the lower derivative bound keep one more cosine term.
The remaining tails alternate with decreasing magnitudes.
Integrating the polynomials and squaring positive quantities
reduces the comparisons to rational arithmetic. The tangent at
$T_0$ and $\pi<22/7$ give $L(T)+\epsilon<0.852822$ on this interval.

For $T\ge\pi$, Cauchy--Schwarz and integration by parts give
\[
 |L(T)|^2\le\int_0^1 V(t)^2\sin^2(Tt)\,dt
 \le \frac12+\frac{V(1)^2+\|(V^2)'\|_2}{4T}<0.719 ,
\]
using $\int_0^1V^2=1$, $V(1)^2<1.5$ and
$\|(V^2)'\|_2^2<1.533$. Hence $M(f)<0.852822$.
The rational comparisons are reproduced by
\path{certificates/verify_septic.py}.

\paragraph{Excluding vanishing overlap.}
Substitution gives
\[
 \begin{aligned}
 c_1&<\frac{0.035407431-0.031141206}{2(1-0.852822)}<0.0144935,\\
 c_2&<\frac{0.035407431-0.031141206}{1-0.852822^2}<0.015645 .
 \end{aligned}
\]
Fix either quotient. Put $(a,b,\nu)=(S-2c_1,2c_1,1)$ for the
orbit and $(a,b,\nu)=(S-c_2,c_2,2)$ for the cone. Thus $a>0$
in both cases. By the definition of $c_j$ and homogeneity, for all $z$,
\[
                 J(z)\le a\|z\|_2^4+b\|z\|_2^{4-\nu}M(z)^\nu .
\]
For a minimizing sequence $f_n$, pass to a subsequence and align
the phase and modulation so $\langle f_n,w\rangle=M(f_n)\to M$.
Then $J(f_n)\to a+bM^\nu$. If $M=0$, every modulation of the
sequence tends weakly to zero, since the functions $w e^{i\tau x}$
span a dense subspace. This contradicts
$\sup|\widehat f_n|^2\ge2J(f_n)$, obtained by Plancherel from
$2J(f_n)\le\|a_{f_n}\|_{L^2(\R)}^2=\int_{\R}|\widehat f_n|^4$
with the $2\pi$ Fourier convention.

\paragraph{Ruling out loss of mass.}
Pass to $f_n\rightharpoonup g$, set $t=\|g\|_2^2$ and
$r_n=f_n-g$. Testing against each modulated $w$ gives
$M(g)\le M$, with equality at zero frequency. Thus $t>0$.
We also have $\limsup M(r_n)\le M$.
Indeed along bounded maximizing frequencies for $r_n$ the
overlap vanishes by weak convergence and compactness of the
test family. At escaping frequencies the overlap of $g$ vanishes
by Fourier decay. As in Theorem~\ref{thm:power-comparison},
$J(f_n)=J(g)+J(r_n)+o(1)$. Applying the homogeneous bound to
each term, with $\|r_n\|_2^2\to1-t$, gives
\[
 a+bM^\nu\le a\big(t^2+(1-t)^2\big)
        +bM^\nu\big(t^{2-\nu/2}+(1-t)^{2-\nu/2}\big).
\]
The second bracket is at most one since $2-\nu/2\ge1$.
The first is strictly smaller than one for $0<t<1$.
Since $a>0$, this forces $t=1$, hence strong convergence.
Proposition~\ref{prop:local-separation} excludes $g\in\mathcal O$,
so continuity gives a minimizer.

\paragraph{Regularity.}
Any minimizer $z$ maximizes $J(z)-bM(z)^\nu$ on the sphere,
with value $a$. Only finitely many $v_j\in\mathcal O$ satisfy
$\Re\langle z,v_j\rangle=M(z)$. Indeed the squared Fourier modulus
of $zw$ is real analytic, tends to zero at infinity and has
positive maximum. Each maximizing frequency fixes the phase.
There are nonnegative $\alpha_j$ summing to one such that
\[
 \begin{aligned}
 4G(z)&=\big(4a+(4-\nu)bM(z)^\nu\big)z
           +\nu bM(z)^{\nu-1}\sum_j\alpha_j v_j,\\
 G(z)(x)&=\tfrac12\int_0^1(x-y)^2a_z(x-y)z(y)\,dy .
 \end{aligned}
\]
Here $a_z(-s)=\overline{a_z(s)}$. Indeed $4G$ is the real gradient
of $J$ by expansion. The one-sided derivative of $M$ along a tangent
$h$ is $\max_j\Re\langle h,v_j\rangle$, by taking limits of maximizing
parameters. Their frequencies stay bounded since the transforms
converge uniformly along the perturbation. If the tangential
projection of $4G(z)$ lay outside the convex hull of those of
$\nu bM(z)^{\nu-1}v_j$, strict separation would give an increasing
direction. Pairing with $z$ fixes the radial term.

The coefficient of $z$ is strictly positive. Continuity of the kernel
therefore gives a continuous representative. For the zero extension
$Z$ approximate $\bar Z$ in $L^1$ by a smooth compactly supported
function with arbitrarily small error $\epsilon$. Moving the
translation onto this approximation and treating the endpoint
strips separately as in Theorem~\ref{thm:power-comparison} gives
$\omega_{a_z}(t)\le\epsilon\omega_z(t)+O_\epsilon(t)$, where
$\omega_z$ uses the closed interval. In the displayed equation the
finite sum is smooth by Lemma~\ref{lem:power-regularity}, so the
resulting multiple of $\epsilon\omega_z(t)$ can be absorbed.
Thus $z$ is Lipschitz. Now $K(s)=s^2a_z(s)/2$ has integrable
weak derivative, giving $z\in C^1$. If $z\in C^j$ for $j\ge1$,
$K$ is $C^j$ separately on each closed half interval by the
correlation integral. Move $j$ derivatives of the convolution onto
$z$ with endpoint terms. Differentiating once more uses
$K'*z^{(j)}$ and the one-sided derivatives through order $j$ at
$x$ and $x-1$. These are continuous up to the endpoints on their
respective sides. Induction proves smoothness.
\end{proof}

\subsection{Conjugate reflection of minimizers}\label{sec:global-reflection}

A symmetry follows from the Euler equation for the global
quotients. Set
\[
 Rf(x)=\overline{f(1-x)},\qquad
 w_\tau(x)=w(x)e^{i\tau(x-1/2)},\qquad
 F_f(\tau)=\langle f,w_\tau\rangle .
\]
Here the inner product is linear in its first argument. Centering
the modulation leaves $M(f)$ unchanged and gives $Rw_\tau=w_\tau$.
Call $\tau$ active if $|F_f(\tau)|=M(f)$.

\begin{proposition}[Conjugate reflection]\label{prop:global-reflection}
Each minimizer for $c_2$ satisfies $Rf=f$ after multiplication
by a constant phase. The same holds for a minimizer $f$ for
$c_1$ if either $M(f)\ge 11/20$ or all active values $F_f(\tau)$
lie on one real line through the origin in $\mathbb C$.
The latter condition holds in particular for a unique active
frequency.
\end{proposition}

\begin{proof}
For a minimizer $f$ write $M=M(f)>0$, $J_f=J(f)$ and take
$(a,b,\nu)$ as in the proof of Theorem~\ref{thm:orbit-attainment}.
Thus $J_f=a+bM^\nu$ and $f$ maximizes $J(g)-bM(g)^\nu$ on the
unit sphere. Let $T$ be the self-adjoint integral operator with
kernel $(x-y)^2a_f(x-y)/2$, so $\langle Tf,f\rangle=J_f$.
At each active $\tau_j$ the aligned orbit vector is
$F_f(\tau_j)w_{\tau_j}/M$. The Euler equation above becomes
\[
 \begin{aligned}
 (T-D)f&=\lambda f,\qquad \lambda=J_f-\nu bM^\nu/4,\\
 Dg&=\frac{\nu bM^{\nu-2}}4
      \sum_j\alpha_j\langle g,w_{\tau_j}\rangle w_{\tau_j}.
 \end{aligned}
\]
The coefficients satisfy $\alpha_j\ge0$, $\sum_j\alpha_j=1$.
Thus $D$ is positive semidefinite. The antiunitary involution $R$
commutes with $D$ since it fixes $w_{\tau_j}$, and with $T$ since
$\overline{T(1-x,1-y)}=T(x,y)$.

\paragraph{A spectral gap from a rank-two projection.}
For a unit vector $g\perp f$ let $P$ project onto the complex span
of $f,g$. Set $A_P(s)=\int_0^{1-s}P(y+s,y)\,dy$. By the kernel
formula for the trace and two applications of Cauchy--Schwarz,
\[
 \begin{aligned}
 \operatorname{Tr}(PT)
 &=\Re\int_0^1 s^2a_f(s)\overline{A_P(s)}\,ds,\\
 |\operatorname{Tr}(PT)|^2
 &\le J_f\int_0^1s^2|A_P(s)|^2\,ds\\
 &\le \frac{J_f}2\iint_{[0,1]^2}
      W(|x-y|)|P(x,y)|^2\,dx\,dy,\qquad W(d)=d^2(1-d).
 \end{aligned}
\]
The factor $1/2$ uses the symmetry of $|P(x,y)|$.
Put $L=2/3$. The even $2L$-periodic extension of $W|_{[0,L]}$
has the absolutely convergent cosine series
\[
 \frac{2}{27}-
 \sum_{\substack{n\ge1\\n\ {\rm odd}}}
 \frac{24}{L(n\pi/L)^4}\cos(n\pi d/L).
\]
Indeed $W'(0)=W'(L)=0$ and $W'''=-6$, so integration by parts
gives these coefficients. The extension majorizes $W$ on $[0,1]$
since $W(L-h)-W(L+h)=2h^3$ for $0\le h\le1/3$.
For any real $\omega$ and orthonormal basis $e_1,e_2$ of the
range of $P$,
\[
 \iint_{[0,1]^2}\cos(\omega(x-y))|P(x,y)|^2\,dx\,dy
 =\sum_{j,l=1}^2\left|\int_0^1e^{i\omega x}e_j(x)
                     \overline{e_l(x)}\,dx\right|^2\ge0 .
\]
At $\omega=0$ this is two. Hence
\[
 J_f+\langle(T-D)g,g\rangle\le\operatorname{Tr}(PT)
 \le\sqrt{2J_f/27}.
\]

To prove simplicity of the top eigenvalue it suffices to show
$(J_f+\lambda)^2/J_f>2/27$, since $J_f+\lambda>0$.
With $u=bM^\nu$ the ratio is
\[
 \frac{(2a+(2-\nu/4)u)^2}{a+u}.
\]
It increases with $u$ at fixed $a>0$, by differentiation. At
fixed $M$ it increases with $S$ and decreases with $b$ since
it equals $(2\sqrt{J_f}-\nu u/(4\sqrt{J_f}))^2$ with positive
quantity inside the square and $J_f=S-b(1-M^\nu)$.
For the cone the ratio exceeds $4(0.0354-0.015645)>2/27$.
For the orbit with $M\ge11/20$, substitution of $S=0.0354$,
$b=0.029$ and $M=11/20$ gives the strict lower bound
$0.0407125^2/0.02235>2/27$. These comparisons use
Lemma~\ref{lem:stability-profile} and
Theorem~\ref{thm:orbit-attainment}.
In either case $\lambda$ is the simple largest eigenvalue of
$T-D$, with gap at least $J_f+\lambda-\sqrt{2J_f/27}$.
Thus $Rf=\xi f$ for some $|\xi|=1$, and multiplying $f$ by
a square root of $\xi$ gives the symmetry.

\paragraph{Collinear active values.}
Rotate the phase so all active values are real and write
$f=u+iv$ with $u=(f+Rf)/2$ and $v=(f-Rf)/(2i)$.
Then $Ru=u$ and $Rv=v$, so $F_u,F_v$ are real on the real axis
and $F_v$ vanishes at every active frequency. Also
$\langle u,v\rangle$ is real and $a_f=a_u+a_v$, since the two
cross-correlations coincide by the substitution $y\mapsto1-s-y$.
Put $q=\|v\|_2^2<1$ since $F_u$ attains modulus $M$.
For $0\le t<1$ set $g_t=u+i\sqrt{1-t}\,v$ and $r=t/(1-tq)$.
Then
\[
 M(g_t)=M,\qquad \|g_t\|_2^2=1-tq ,
\]
since $|F_{g_t}|^2=F_u^2+(1-t)F_v^2$ decreases pointwise and
stays fixed at the active frequencies. The normalized vector
$h_r=g_t/\|g_t\|_2$ satisfies
\[
 a_{h_r}=a_f+r(qa_f-a_v),\qquad M(h_r)^\nu=M^\nu(1+rq)^{\nu/2}.
\]
It follows that $J(h_r)-bM(h_r)^\nu$ is convex in $r$. Its right
derivative at zero is zero. Indeed $h'_0=(qf-iv)/2$ is tangent
and $Dv=0$, so the derivative of $J$ is
$4\Re\langle Tf,h'_0\rangle=2q\langle Df,f\rangle
=q\nu bM^\nu/2$, exactly that of the penalty.
Maximality at zero forces constancy. The squared norm defining
$J$ would be strictly convex unless $a_v=qa_f$, hence
$(1-q)a_v=q a_u$.

If $q>0$, take Fourier transforms in this last identity.
The centered transforms $\int_0^1 u(x)e^{-i\tau(x-1/2)}\,dx$
and its analogue for $v$ are entire and real on the real axis.
Their squares are proportional, so the identity theorem applied
to the factored difference of squares and Fourier uniqueness give
$v=\pm\sqrt{q/(1-q)}\,u$ with a single sign. This contradicts
the active values of $F_u$ and $F_v$. Hence $q=0$.
\end{proof}

After this phase choice the real part is even and the imaginary
part odd about $1/2$. This symmetry alone does not force either
part to vanish.

\subsection{An entropy minimum and a strict improvement of the exponent}
\label{sec:entropy-minimum}

The quartic inequality has a dual formulation on the triples
parametrizing an autocorrelation product. In that formulation
stability improves the coefficient of the marginal entropy.

Let $\Omega$ consist of $(x,y,z,r)\in[0,1]^4$ with $r=y+z-x$
and define
\[
 d\rho=\tfrac{15}2\big((x-y)^2+(x-z)^2\big)\,dx\,dy\,dz .
\]
For a probability law $\pi$ on $\Omega$ write $\bar\pi$ for the
average of its four coordinate marginals. Write $D(\pi\mid\rho)$
for the relative entropy $\int\log(d\pi/d\rho)\,d\pi$, taking value
$+\infty$ without absolute continuity. We take the extrema below
over laws with finite entropy relative to $\rho$. The marginal
entropy relative to Lebesgue measure is then finite by Jensen's
inequality and boundedness of the marginal densities of $\rho$.

\begin{proposition}[Entropy minimum and strict marginal inequality]\label{prop:entropy-minimum}
The leading coefficient satisfies
\[
 \log(2C_1/15)=\min_\pi
      \big\{D(\pi\mid\rho)-2D(\bar\pi\mid dx)\big\}.
\]
The unique minimizer $\rho_w$ and its common marginal $\mu$ are
\[
 d\rho_w=\frac{w(x)w(y)w(z)w(r)}{30S}\,d\rho,\qquad d\mu=w^2\,dx .
\]
Moreover
\[
  2<\inf_{\bar\pi\ne\mu}
       \frac{D(\pi\mid\rho_w)}{D(\bar\pi\mid\mu)}<\frac{59}{20}.
\]
\end{proposition}
\begin{proof}
For nonnegative $v$, integration over the signed difference $y-x$
and interchange of $y,z$ give
$\int v(x)v(y)v(z)v(r)\,d\rho=30J(v)$.
Thus $\rho$ has mass one by $J(1)=1/30$, and $\rho_w$ also has
mass one. The permutations preserving the two opposite pairs
$\{x,r\},\{y,z\}$, allowing interchange of the pairs, act
transitively and preserve the density and volume. Differentiating
$J(w(1+t h))$ at zero for bounded real $h$ gives $4S\int h\,d\mu$
by stationarity, proving the marginal assertion.

Put $Z(g)=\int g(x)g(y)g(z)g(r)\,d\rho_w$ for $g\ge0$.
For any $c>0$ the two assertions
\[
 \begin{aligned}
 D(\pi\mid\rho_w)&\ge cD(\bar\pi\mid\mu)&&\text{for all }\pi,\\
 Z(g)&\le\left(\int g^{4/c}\,d\mu\right)^c&&\text{for all }g
 \end{aligned}
\]
are equivalent. Indeed for bounded real $h$ set $g=\exp(ch/4)$
and apply $\log\int e^H\,dP=\sup_Q(\int H\,dQ-D(Q\mid P))$
to $H=(c/4)\sum_{j=1}^4h(x_j)$ and $P=\rho_w$, denoting
the four coordinates by $x_j$. The formula follows by subtracting
the entropy relative to the normalized exponential tilt.
Conversely the supremum of $\int h\,dQ-\log\int e^h\,dP$
over bounded $h$ equals $D(Q\mid P)$ by truncating the log density.
Truncation also extends the product inequality to arbitrary
nonnegative inputs. For $c=2$ this inequality is precisely
$J(wg)\le S\|wg\|_2^4$. Changing reference measures gives
\[
 D(\pi\mid\rho)-2D(\bar\pi\mid dx)
 =-\log(30S)+D(\pi\mid\rho_w)-2D(\bar\pi\mid\mu).
\]
Since $4C_1S=1$, this proves the formula with equality at $\rho_w$.

For nonnegative $g$ of unit $L^2(\mu)$ norm let $b=\|g-1\|_{L^2(\mu)}$.
The triangle inequality gives $d_1(wg)=b$, so
$Z(g)\le1-c_1 b^2/S$. We claim $Z(g^{3/2})\le1+C b^2$
with $C$ independent of $g$. In fact
\[
 \int\prod_{j=1}^4 |g_j(x_j)|\,d\rho_w
 \le C_0\prod_{j=1}^4\|g_j\|_{L^{4/3}(\mu)},\qquad
 C_0=\frac1{2S(\min w)^2}.
\]
Any three coordinates parametrize $\Omega$ with unit absolute
Jacobian. Apply H\"older with exponent four to the four products
$\prod_{j\ne i}|(wg_j)(x_j)|^{1/3}$ and use
$\|wg_j\|_{L^{4/3}(dx)}\le(\min w)^{-1/2}\|g_j\|_{L^{4/3}(\mu)}$.
For $Y=g^{3/2}-1$ the mean is nonpositive and
\[
 \|Y\|_{L^{4/3}(\mu)}
 \le\tfrac32 b\,\|\sqrt{\max(g,1)}\|_{L^4(\mu)}\le2b .
\]
Expand the product of $1+Y$ and use $b\le\sqrt2$ to prove the claim.
For sufficiently small fixed $\theta>0$ we now have
\[
 Z(g^{1+\theta/2})
 \le Z(g)^{1-\theta}Z(g^{3/2})^\theta
 \le\exp\!\left[\big(C\theta-(1-\theta)c_1/S\big)b^2\right]\le1 .
\]
Homogeneity gives the product inequality for $c=2+\theta$.
In particular the entropy excess in the minimum formula dominates
$\theta D(\bar\pi\mid\mu)$. Equality forces $\bar\pi=\mu$ and
then $D(\pi\mid\rho_w)=0$, proving uniqueness.

Finally take $\epsilon=1/32$ and
$v=\mathbf1_{[0,\epsilon]\cup[1-\epsilon,1]}$.
The triangular correlation near lag $1-\epsilon$ gives
$J(v)\ge(2/3)(1-2\epsilon)^2\epsilon^3$.
At $c=59/20$ the product inequality with $g=v/w$ and Jensen's
inequality for $(w^2)^{1-2/c}$ would give, by
Lemma~\ref{lem:stability-profile} and reflection,
\[
 J(v)\le S(2\epsilon)^c(1.54)^{c-2}
 <0.036\cdot8\cdot(6/5)\cdot1.54\,\epsilon^3<0.54\epsilon^3 ,
\]
using $16^{1/20}<6/5$. This contradicts the preceding lower bound.
\end{proof}

\section{Conclusion}\label{sec:conclusion}
At large powers stability in \eqref{eq:sharp-power} depends on
whether one allows phases to vary.
The profile on the half-line determines the leading value of
$pS_p$. The cost of changing relative phase depends on the much
smaller values between the two ends. The normalized correction
$(\log\gamma_p+p\log_2 p)/p$ oscillates. The interval of its limit points has length
approximately $4.619\cdot10^{-8}$. To detect the oscillation
at a specified finite power one would also need an effective
bound on the remainder in Theorem~\ref{thm:dyadic-phase}.
A first question is whether the error in
Theorem~\ref{thm:macro-profile} at the midpoint is $O(\log p)$.

For the quadratic weight, does every minimizer of $c_1$ satisfy
$f(x)=\overline{f(1-x)}$ after a constant phase change?
Proposition~\ref{prop:global-reflection} shows that a counterexample
would have $M(f)<11/20$ and at least two active frequencies with
values of $F_f$ whose ratio is nonreal.

\appendix
\section{Measuring the oscillation of the phase stability constant}\label{app:dyadic-amplitude}
Proposition~\ref{prop:strict-dyadic} proves nonconstancy by analytic
continuation. Here we give an independent interval proof that also
measures the oscillation. We use only
the half-line maximizer and transform of
Theorems~\ref{thm:power-large} and~\ref{thm:periodic-tilt}.
Write $v=u_\infty$, extended by zero to the left, and
\[
 I(f)=\int_0^\infty e^{-s}|(f*f)(s)|^2\,ds,\qquad
 M=I(v)=\sup_{\|f\|_2=1}I(f),\qquad
 F(s)=\int_0^\infty e^{sx}v(x)\,dx .
\]
Thus $v$ is nonnegative of norm one, $F$ is entire, $L=\log F$
on the real line, $H(s)=\lim_{n\to\infty}2^{-n}L(s+n)$ and
$A(s)=2^{-s}H(s)$ has period one. The convex conjugate of $H$
is $I_*(x)=x\log_2 x+xP(\log_2 x)$ for $x>0$.
The small oscillation of $Q$ comes from the near constancy of $A$.
Indeed we shall show that the length of the range of $Q$ is
$\log_2(\max A/\min A)$. This lets us measure the oscillation
without numerically differentiating $H$ or inverting $H'$.

\begin{theorem}[Oscillation and extremal phases]\label{thm:dyadic-amplitude}
Outward-rounded interval arithmetic gives the bounds
\[
 \begin{gathered}
 1.8308\cdot10^{-8}<A(1/2)-A(0)<1.8310\cdot10^{-8},\\
 4.6188\cdot10^{-8}<\max P-\min P<4.6190\cdot10^{-8}.
 \end{gathered}
\]
Modulo one, all minimizing phases of $P$ lie in $(.1805,.1825)$
and all maximizing phases lie in $(.6805,.6825)$. The enclosures
do not establish uniqueness of either phase. In particular,
\[
 .50049861<Q(t)<.50049867\qquad(t\in\R).
\]
\end{theorem}

\begin{proof}
The finite inequalities below are checked by
\path{certificates/verify_dyadic.py} using outward-rounded Arb balls.
We first control the distance from a trial to the global maximizer.
Then we propagate the error through the transform and interpolate a
finite analytic sum on a full period.

\paragraph{A lower bound on the overlap.}
For $g\ge0$ on the line we need
\[
 \|g*g\|_2^2\le\frac4{3\sqrt3}\|g\|_{4/3}^4 .
\]
Here is a heat equation proof. On the three-plane
$E=\{x_1+x_2=x_3+x_4\}$ in $\R^4$ the projected coordinate vectors
have length $\sqrt3/2$. Their unit directions $u_i$ satisfy
$\sum_i c\,u_i\otimes u_i=1_E$ with $c=3/4$, where $1_E$ denotes
the identity operator. Starting with nonzero continuous compactly
supported $g$, let $W(t,r)$ be the heat evolution of
$g(\sqrt3\,r/2)^{4/3}$, with $\partial_t W=\partial_r^2 W$.
Put $B(t,x)=\prod_i W(t,\langle u_i,x\rangle)^c$.
For $t>0$ differentiation and integration by parts on $E$ give
\[
 \frac{d}{dt}\int_E B\,dx
 =\int_E B\left(\sum_i c a_i^2-\left|\sum_i c a_i u_i\right|^2\right)dx
 \ge0,\qquad
 a_i=\partial_r\log W(t,\langle u_i,x\rangle).
\]
The synthesis map with columns $\sqrt c\,u_i$ has norm one.
The Gaussian kernel and compact initial support give Gaussian decay
of $B$ and at most linear growth of the $a_i$ on compact positive
time intervals. At zero the integral tends to
$\int_E\prod_i g(x_i)\,dx=2\|g*g\|_2^2$ by the surface Jacobian.
At infinity set $x=\sqrt t\,y$. Then
$\sqrt t\,W(t,\sqrt t\,r)$ tends to the initial mass times
$e^{-r^2/4}/\sqrt{4\pi}$ and is bounded by $C e^{-r^2/8}$ for
$t\ge1$. Since $\sum_i c\langle u_i,y\rangle^2=|y|^2$,
the limiting integral is the cube of the mass
$(2/\sqrt3)\int g^{4/3}$. This proves the inequality, extending
by nonnegative approximation and Fatou's lemma.

Apply it to $g=e^{-x/2}v$ on the half-line extended by zero.
H\"older applied to $g^{4/3}=(e^{-x}v)^{2/3}(v^2)^{1/3}$ gives
\[
 M\le\frac4{3\sqrt3} F(-1)^2 .
\]
Consequently, if a real unit trial $z$ satisfies
$m=I(z)>.312$ and $\langle z,\sqrt2 e^{-x}\rangle>.98$, then
$F(-1)>.63$ and $\langle v,\sqrt2 e^{-x}\rangle>.90$.
Projection off the common unit vector gives
\[
 a=\langle v,z\rangle>.90\cdot.98-\sqrt{(1-.90^2)(1-.98^2)}>.795 .
\]

\paragraph{Testing the Euler equation against the trial.}
Use real spaces and set
\[
 \begin{aligned}
 B_z h(s)&=e^{-s/2}(z*h)(s),& K_z(x,y)&=e^{-x-y}(z*z)(x+y),\\
 g&=K_z z,& Q_z&=K_z+2B_z^*B_z .
 \end{aligned}
\]
We also denote the integral operator by $K_z$. Let $S$ project onto
$z^\perp$. The trial will satisfy, for every unit $h\perp z$,
\[
 \langle h,Q_z h\rangle<.22,\qquad
 |\langle B_z h,B_h h\rangle|<.105,\qquad
 \epsilon=\|g-mz\|_2<3\cdot10^{-26}.
\]
Write $v=az+t h$, $t=\sqrt{1-a^2}$. For $t>0$ we have $t/a<.77$.
Pairing $Mv=K_v v$ with $z$ and expanding gives
\[
 aM=a^3m+3a^2t\langle h,g\rangle
       +at^2\langle h,Q_z h\rangle+t^3\langle B_z h,B_h h\rangle .
\]
Since $M\ge m$, $(.312-.22-.77\cdot.105)t\le3a\epsilon$.
Thus, including $t=0$,
\[
 \|v-z\|_2=\sqrt{2/(1+a)}\,t\le290\epsilon=:\delta .
\]
This step does not require $z$ to be positive.

\paragraph{Reduction to finite integrals.}
The symmetrization $D$ of the kernel $e^{-x-y}z(x+y-w)$ in
three nonnegative variables pairs with $h^{\otimes3}$ to give
$\langle B_z h,B_h h\rangle$. Write $U$ for the squared norm
of one unsymmetrized term and $V$ for the inner product of two
different terms. Then $\|D\|^2=(U+2V)/3$, with
\[
 U=\int_0^\infty e^{-2x}(x/2+1/4)z(x)^2\,dx,\qquad
 V=\frac14\iint_{\R_+^2}e^{-x-y-|x-y|/2}z(x)z(y)\,dx\,dy .
\]
For $U$ integrate over the sum of the first two variables.
For $V$ use the arguments $x+y-w,x+w-y$ of the two factors
and $y+w$, whose lower limit is $|y-w|$, with Jacobian $1/4$.
Contracting $D$ successively with $z$ gives $Q_z/3$, $g$, $m$.
Expanding the three projections therefore gives
\[
 \|S^{\otimes3}D\|^2
 = (U+2V)/3-\|Q_z\|_{\mathrm{HS}}^2/3+3\|g\|_2^2-m^2 .
\]
The verifier bounds this by $.105^2$.

Put $B=S Q_z S$ and let $f$ be $S(xz')$ normalized to norm one.
Since $Q_z z=3g$,
\[
 \|B\|_{\mathrm{HS}}^2=\|Q_z\|_{\mathrm{HS}}^2-18\|g\|_2^2+9m^2.
\]
Take $\alpha=\langle f,Q_z f\rangle$,
$\beta^2=\|Q_z f\|_2^2-\langle z,Q_z f\rangle^2-\alpha^2$, and
$\rho^2=\|B\|_{\mathrm{HS}}^2-\alpha^2-2\beta^2$.
On splitting $z^\perp$ along $f$, the off-diagonal vector has
norm $\beta$ and the remaining block has Hilbert--Schmidt norm
$\rho$. The largest eigenvalue of
$\left(\begin{smallmatrix}\alpha&\beta\\\beta&\rho\end{smallmatrix}\right)$
therefore bounds the quadratic form on the unit sphere. The verifier
gives an upper bound below $.22$.

To specify the trial, start with $e^{-4x}$. Apply $z\mapsto K_z z$
and project onto the span of $e^{-4x}L_j(8x)$, $0\le j\le50$, where
$L_j(y)=\sum_{i=0}^j\binom ji(-y)^i/i!$. The squared norms of these
orthogonal functions are $1/8$ by integration of the polynomials.
Divide by the value at zero and retain the binary centers of the
polynomial coefficients at 512-bit working precision. Repeat this
step 160 times. Only the resulting polynomial, normalized in $L^2$,
is used in the verification. No rate of convergence of the iteration
or accuracy of the centers as approximations is assumed.

All the integrals just used reduce to polynomial moments
$\int_0^\infty e^{-r x}x^j/j!\,dx=r^{-j-1}$. In particular,
for $z=e^{-4x}p(x)$ the polynomial in $z*z$ has divided-power
coefficients $\sum_{i+j=n-1}p_i p_j$ at index $n$, by the beta
integral. At $(x+y,y)$, $x,y\ge0$, the kernel of $B_z^*B_z$ equals
\[
 e^{-5x-y}\int_0^\infty e^{-9u}p(x+u)p(u)\,du .
\]
Using symmetry for the other triangle computes both $\|Q_z\|_{\mathrm{HS}}^2$
and $Q_z f$. The finite checks give $.312<m<.313$, the required overlap,
and $\epsilon^2=\|g\|_2^2-m^2<(3\cdot10^{-26})^2$.

\paragraph{Propagation to positive Laplace arguments.}
The self-convolutions of $z,v$ are bounded by one and their difference
by $2\delta$. Hence $|M-m|\le4\delta$. The Euler equation gives
$v(x)\le e^{-x}/(\sqrt2 M)<3e^{-x}$. Splitting at $100$ gives
\[
 \|v-z\|_1\le 10\delta+e^{-100}
 \left(3+\sum_j|p_j|/3^{j+1}\right)=:\delta_1 .
\]
For $u\ge0$, write
\[
 M F(u)=F(u-1)^2F(-u)-T(u),\qquad
 T(u)=\iint_{\R_+^2}e^{-y-uw}(v*v)(y)v(y+w)\,dw\,dy .
\]
This follows by completing the inner integral in the Euler equation.
Substituting $z$ in $F(-u)$ and $T(u)$ costs at most $\delta_1$
and $\delta_1+6\delta$, respectively, since $\|v\|_1\le3$.
Both substituted integrals use the same polynomial moments.
For $0\le x\le1$ start from $F(x-1)$ and advance at $u=x,x+1,\ldots$.
With 224-bit working precision the verifier gives
$F(5)>4\cdot10^8$, $L(6)<40$ and $L(7)-L(6)<40$.

\paragraph{A smooth approximation on one period.}
For $5\le s\le6$ use
\[
 G_0(s)=2^{-s}\left(L(s)+
 \sum_{j=1}^{58}2^{-j}\log\frac{F(-s-j)}{M}\right).
\]
Write $a_0=F(-1)$ and
$\mu=F'(-1)/a_0\le1/(2a_0)<.8$. For $u\ge6$ convexity gives
$F(-u)\ge a_0 e^{-(u-1)\mu}$ and $F(u-1)\ge F(5)e^{(u-6)\mu}$.
Also $T(u)\le a_0^2/\sqrt{2u}$ by Cauchy--Schwarz in $w$. Thus
\[
 0\le\frac{T(u)}{F(u-1)^2F(-u)}
 \le\frac{a_0 e^{(11-u)\mu}}{\sqrt{2u}F(5)^2}
 \le\frac{e^4}{\sqrt{12}F(5)^2}=:\eta<1/2 .
\]
The omitted logarithmic correction costs at most $2\eta$ at each
step. Moreover $-u\le\log(F(-u)/M)\le0$, using the preceding lower
bound and $F(-u)\le1/\sqrt{2u}<M$. Telescoping
$L(u)-2L(u-1)$ yields
\[
 |A(s)-G_0(s)|\le (2\eta+66\cdot 2^{-58})/32<3\cdot10^{-17}.
\]
In particular the enclosures at $s=5,11/2$ give the claimed
half-period difference.

For real $y\le6$ and complex $|w|\le1/80$, positivity and convexity
give
\[
 \left|\frac{F(y+w)}{F(y)}-1\right|
 \le\frac{F(y+1/80)}{F(y)}-1
 \le \exp\big((L(7)-L(6))/80\big)-1<2/3 .
\]
Each logarithm extends analytically to the disk with change less
than two. The real negative log ratios have modulus at most $64$,
so $|G_0|<10$ on these disks centered at $s\in[5,6]$.
Hence $|G_0^{(13)}|/13!\le10\cdot80^{13}$ by Cauchy's estimate.

Divide $[5,6]$ into $512$ equal cells, numbered from zero.
Interpolate $G_0$ at the thirteen equally spaced nodes of each
closed cell, spacing $h=1/(12\cdot512)$. Between nodes $i$ and
$i+1$ the product of the distances to all nodes is at most
$h^{13}(i+1)!(12-i)!/4\le h^{13}12!/4$. The interpolation
error is at most $10(80h)^{13}12!/4<4\cdot10^{-16}$.
In each cell take the smallest and largest Bernstein coefficients
of the interpolating polynomial and enlarge the resulting range
by both error bounds. The Bernstein basis is nonnegative and sums
to one. Using also the node values as witnesses, the verifier gives
\[
 \begin{aligned}
 .5971449314439&<a_-:=\min A<.5971449314441,\\
 .5971449505618&<a_+:=\max A<.5971449505620 .
 \end{aligned}
\]
All cells except $488$ have lower bound larger than an upper bound
for a sampled value. All except $232$ have upper bound smaller
than a lower bound for a sampled value. Thus every minimum occurs
in cell $488$ and every maximum in cell $232$.

\paragraph{Returning to the tail correction.}
The exponential bounds $a_-2^s\le H(s)\le a_+2^s$ give
\[
 b(a_+)\le P\le b(a_-),\qquad
 b(a)=-\log_2(a\log 2)-1/\log 2
\]
by taking convex conjugates. At contact with $a2^s$ the derivatives
coincide, so equality holds at the phase
$s+\log_2(a\log 2)$ modulo one. Conversely, for equality at the
lower bound test the maximizing slope for the upper exponential in
the conjugate of $H$. For equality at the upper bound test a
maximizing slope for $H$ in the conjugate of the lower exponential.
In either case equality forces contact and the same phase relation.
Applying these formulas to the certified cell bounds gives the
phase intervals stated above and
$\max P-\min P=\log_2(a_+/a_-)$ in the asserted interval.
In particular,
\[
 \begin{aligned}
 -.170081745878&<\min P<-.170081745876,\\
 -.170081699689&<\max P<-.170081699687 .
 \end{aligned}
\]
Finally $Q=1-P-2G(1/2)$. Expanding $-\log(1-z)$ and summing
the geometric series gives $G(1/2)=\sum_{r\ge2}1/(r(2^r-2))$.
After $r=40$ the remainder is at most $2/(41\cdot2^{40})$.
Together these bounds give the asserted range of $Q$.
\end{proof}

\section*{Declarations}
\subsection*{Use of artificial intelligence}
The author used Fable (Claude Code), Astra (OpenAI Codex)
and Deep Review (Google) to explore the problem, develop and review
the analytical arguments, check calculations and revise the manuscript.
The author takes full responsibility for the arguments and the text.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The Zenodo DOI for this article and its verification files is
\href{https://doi.org/10.5281/zenodo.25841034}{\texttt{10.5281/zenodo.25841034}}.
From the directory containing \path{README.md}, run
{\footnotesize
\begin{verbatim}
uv run --frozen --project verification/ac python \
    certificates/verify_autocorrelation.py
\end{verbatim}
}
This checks the six power intervals, both polynomial trial calculations,
the folded kernel integrals and the numerical inequalities in
Theorem~\ref{thm:power-concave}, the example following
Proposition~\ref{prop:convex-criterion} and the spectral ratios in
Proposition~\ref{prop:global-reflection} by rational arithmetic.
In the same command replace the script name by \path{verify_septic.py}
to check the degree-seven competitor for the two stability constants,
or by \path{verify_dyadic.py} to check Appendix~\ref{app:dyadic-amplitude}.
Figure~\ref{fig:endpoint-concentration} describes the numerical
iteration used for illustration. The proofs are independent of
the plotted approximations.

\end{document}